\documentclass[10pt,reqno,oneside]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=5.85in,textheight=8.9in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{slashed}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!40!black,citecolor=blue!40!black,urlcolor=blue!40!black]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\newcounter{subsec}[section]
\renewcommand{\thesubsec}{(\roman{subsec})}
\makeatletter
\newcommand{\subsec}[1]{%
  \par\addvspace{1.2\bigskipamount}%
  \refstepcounter{subsec}%
  \noindent{\bfseries\thesubsec\ #1.}\par\nobreak\smallskip
  \@afterindentfalse\@afterheading}
\makeatother

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\HH}{\mathbb{H}}
\newcommand{\F}{\mathbb{F}_2}

\newcommand{\RP}{\mathbb{RP}}

\newcommand{\g}{\mathfrak{g}}
\newcommand{\so}{\mathfrak{so}}
\newcommand{\fs}{\mathfrak{s}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cG}{\mathcal{G}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cK}{\mathcal{K}}
\newcommand{\cN}{\mathcal{N}}

\newcommand{\PP}{\mathbb{P}}
\newcommand{\VV}{\mathbb{V}}

\newcommand{\Psq}{\mathcal{P}}
\newcommand{\Gl}{\mathrm{Gl}}
\newcommand{\Dirac}{\slashed{D}}
\newcommand{\dd}{\mathrm{d}}

\newcommand{\SO}{\mathrm{SO}}
\newcommand{\Orth}{\mathrm{O}}
\newcommand{\SU}{\mathrm{SU}}
\newcommand{\U}{\mathrm{U}}

\newcommand{\Spin}{\mathrm{Spin}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\KO}{\mathrm{KO}}
\newcommand{\KSp}{\mathrm{KSp}}

\DeclareMathOperator{\ind}{ind}

\DeclareMathOperator{\image}{im}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\End}{End}

\DeclareMathOperator{\Isom}{Isom}
\DeclareMathOperator{\ad}{ad}

\DeclareMathOperator{\Diff}{Diff}

\DeclareMathOperator{\ev}{ev}
\DeclareMathOperator{\Sq}{Sq}
\DeclareMathOperator{\pr}{pr}

\DeclareMathOperator{\Sym}{Sym}

\hypersetup{pdftitle={K3 \# K3 remembers its summands modulo two},
  pdfauthor={P. B. Kronheimer}}

\begin{document}

\title[K3\,\#\,K3 remembers its summands]{K3\,\#\,K3 remembers its summands modulo two}

\author{P. B. Kronheimer}

\date{December 2026}

\begin{abstract}
Let $X$ be the connected sum of two K3 surfaces. The connected-sum decomposition
splits $H^2(X;\F)$ as an orthogonal direct sum $V_1\oplus V_2$. We show that the same
splitting is obtained from any smoothly embedded three-sphere which decomposes $X$
into two homotopy K3 surfaces. It follows that every diffeomorphism of $X$ preserves
the splitting up to interchanging the two summands, and that the reflection in a
class of square $-2$ is not induced by a diffeomorphism if the class has non-zero
reduction mod~$2$ in both summands. The proof uses a three-dimensional moduli space of
instantons on $X$ which is not cut down by any incidence conditions. When the neck is
long, this moduli space consists of an odd number of copies of the gluing parameter
space $\SO(3)$, and we show that it cannot be the whole boundary of the parametrized
moduli space $W$ of a path of metrics. For this manifold, the index bundle of the
deformation operator differs from the base-point bundle by a quaternionic class, and
the sum of the two has a canonical spin structure. Using it, we calculate the
signature of $W$ modulo eight in two ways, one for each side of the neck, and the two
answers differ by four.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

\subsec{The main result}\label{ss:results}
Let $K$ be a K3 surface with its complex orientation, and let
\[
    X = K_1 \mathbin{\#} K_2
\]
be the connected sum of two copies of $K$. To form the connected sum one removes a ball
from each summand and joins the two boundary components by a neck $[-1,1]\times S^3$.
We write $S_0\subset X$ for the three-sphere $\{0\}\times S^3$ in the middle of the
neck. Cutting $X$ along $S_0$ exhibits the intersection form of $X$ as an orthogonal
direct sum,
\begin{equation}\label{eq:Lsplit}
    H^2(X;\Z) = L_1\oplus L_2, \qquad L_i = H^2(K_i;\Z).
\end{equation}
How much of this decomposition is determined by the smooth manifold $X$ alone, once the
sphere $S_0$ has been forgotten? One version of the question asks which decompositions
of $H^2(X;\Z)$ arise from other embedded three-spheres in $X$. Another asks whether a
diffeomorphism of $X$ can mix the cohomology of the two summands. These questions are
discussed in the foreword to \cite{KMK3}, in connection with a question of Anubhav
Mukherjee. In this paper we give an answer for cohomology with coefficients in the
field $\F$ of two elements. Let
\begin{equation}\label{eq:Vsplit}
    V = H^2(X;\F) = V_1\oplus V_2, \qquad V_i = L_i/2L_i .
\end{equation}

Let $S\subset X$ be a smoothly embedded three-sphere. Since $H_1(X;\F)=0$, the sphere
$S$ separates $X$, and by attaching a ball to each of the two pieces we obtain closed
manifolds $Z_1$, $Z_2$ and a diffeomorphism $X\cong Z_1\mathbin{\#} Z_2$. In this way
$S$ determines a decomposition
\begin{equation}\label{eq:VSsplit}
    V = V_1^S\oplus V_2^S , \qquad V_i^S = H^2(Z_i;\F),
\end{equation}
which is orthogonal with respect to the intersection pairing. By a \emph{homotopy K3
surface} we mean a closed, smooth four-manifold which is homotopy equivalent to a K3
surface.

\begin{theorem}\label{thm:sphere}
Let $S\subset X$ be a smoothly embedded three-sphere which decomposes $X$ as the
connected sum of two homotopy K3 surfaces. Then the decomposition \eqref{eq:VSsplit}
of $H^2(X;\F)$ determined by $S$ coincides with the decomposition \eqref{eq:Vsplit},
up to the order of the two summands. Equivalently, the class represented by $S$ in
$\pi_3(X)\otimes\Z/2$ is equal to the class represented by $S_0$.
\end{theorem}

\begin{remark}\label{rem:pi3}
The second formulation is a translation of the first, by means of J.~H.~C.~Whitehead's
description of the third homotopy group of a simply connected four-manifold
\cite{Whitehead49, Whitehead50}; see also \cite{Milnor}. Let $Z$ be a closed, oriented,
simply connected four-manifold, let $\Lambda=H^2(Z;\Z)$, and let $\Sym(\Lambda)$ be the
group of endomorphisms of $\Lambda$ which are self-adjoint with respect to the
intersection form. Let $B\subset Z$ be a ball. The complement $Z\setminus B$ has the
homotopy type of a wedge of two-spheres, and the third homotopy group of a wedge of
two-spheres is freely generated by the Hopf maps of the individual spheres and the
Whitehead products of the pairs. There is an isomorphism
\[
     \pi_3(Z\setminus B) \cong \Sym(\Lambda)
\]
with the following two properties. First, if $a\in\pi_2(Z\setminus B) = H_2(Z;\Z)$ is
the Poincar\'e dual of a class $\hat a\in\Lambda$, and $\eta:S^3\to S^2$ is the Hopf
map, then the class $a\circ\eta$ corresponds to the endomorphism $x\mapsto (x\cdot \hat
a)\,\hat a$. Second, the class of the sphere $\partial B$, suitably oriented,
corresponds to the identity: this is the statement that the attaching map of the
four-cell of $Z$ is given by the intersection form. It follows that
\[
     \pi_3(Z) \cong \Sym(\Lambda)\,/\,\Z\cdot 1 .
\]
For the manifold $X$, this is a free abelian group of rank $989$.

Now let $S$ be a three-sphere which decomposes $Z$ as a connected sum
$Z_1\mathbin{\#}Z_2$. Then $S$ is the boundary of the complement of a ball in $Z_1$.
So the preceding paragraph, applied to $Z_1$, shows that the class of $S$ in
$\pi_3(Z)$, for one of the two orientations of $S$, is the class of the orthogonal
projection of $\Lambda$ onto the summand $H^2(Z_1;\Z)$. The projection onto the other
summand represents the same class up to sign, because the two projections have sum
$1$. In particular, the class of $S$ in $\pi_3(Z)$ is zero if and only if one of the
two components of $Z\setminus S$ has trivial second homology.

Returning to $X$, we see that $\pi_3(X)\otimes\Z/2$ is the group of endomorphisms of
$V$ which are self-adjoint with respect to the pairing, modulo the subgroup $\{0,1\}$.
The class of a sphere $S$ has two representatives there, namely the projection of $V$
onto $V_1^S$ with kernel $V_2^S$ and the projection onto $V_2^S$ with kernel
$V_1^S$. So the class of $S$ in $\pi_3(X)\otimes\Z/2$ determines the unordered pair
$\{V_1^S, V_2^S\}$, and is determined by it.
\end{remark}

The hypothesis of Theorem~\ref{thm:sphere} holds whenever it is not ruled out by the
homology of the two pieces:

\begin{proposition}\label{prop:pieces}
Let $S\subset X$ be a smoothly embedded three-sphere. If both components of
$X\setminus S$ have non-zero second homology, then $S$ decomposes $X$ as the connected
sum of two homotopy K3 surfaces.
\end{proposition}

As explained in Remark~\ref{rem:pi3}, the condition on the homology in this
proposition is the condition that the class of $S$ in $\pi_3(X)$ is non-zero. So
Theorem~\ref{thm:sphere} and Proposition~\ref{prop:pieces} have the following
corollary.

\begin{corollary}\label{cor:pi3}
Let $S\subset X$ be a smoothly embedded three-sphere whose class in $\pi_3(X)$ is
non-zero. Then the class represented by $S$ in $\pi_3(X)\otimes\Z/2$ is equal to the
class represented by $S_0$.
\end{corollary}

Proposition~\ref{prop:pieces} is a statement about intersection forms. The forms of
$Z_1$ and $Z_2$ are even and unimodular, and their direct sum is the form of $X$; the
assertion is that, if neither of them is zero, then both are isomorphic to the
intersection form of a K3 surface. One way to prove this is to appeal to the theorem
of Hopkins, Lin, Shi and Xu \cite[Corollary~1.13]{HLSX}, that a closed, simply
connected, smooth spin four-manifold $Z$ which is not homeomorphic to $S^4$,
$S^2\times S^2$ or a K3 surface satisfies
\[
    b_2(Z) \ge \tfrac{10}{8}\, |\sigma(Z)| + 4 .
\]
Indeed, the manifolds $Z_1$ and $Z_2$ are simply connected, by van Kampen's theorem,
and their intersection forms are even, so they are spin. Their signatures are
therefore divisible by $16$, by Rokhlin's theorem, while
\[
    \sigma(Z_1)+\sigma(Z_2) = -32, \qquad b_2(Z_1)+b_2(Z_2) = 44 .
\]
If $b_2(Z_1)$ and $b_2(Z_2)$ are both positive, the inequality rules out
$|\sigma(Z_i)|\ge 32$, so both signatures are $-16$. Each $Z_i$ is then either
homeomorphic to a K3 surface, with $b_2(Z_i)=22$, or has $b_2(Z_i)\ge 24$; and since
the two Betti numbers add up to $44$, both $Z_i$ are homeomorphic to K3 surfaces.

The proof of Proposition~\ref{prop:pieces} which we give in
Section~\ref{sec:moduli}\ref{ss:pieces} does not use \cite{HLSX}. It has three steps.
Donaldson's theorem on definite forms \cite{Don86} shows that neither of the two
intersection forms is definite. The main gauge-theoretic result of this paper,
Theorem~\ref{thm:existence}, which is described below, is then applied to metrics on
$X$ with a long neck along $S$, and it shows that $b^+(Z_1)=b^+(Z_2)=3$. Finally,
Furuta's inequality $b_2\ge \frac{10}{8}|\sigma|+2$ for spin four-manifolds
\cite{Furuta} shows that a manifold $Z_i$ with $b^+(Z_i)=3$ has $\sigma(Z_i)\ge -16$,
and so both signatures are $-16$. The proof of Theorem~\ref{thm:sphere} itself uses
neither \cite{HLSX} nor the theorems of Donaldson and Furuta.

Theorem~\ref{thm:sphere} concerns only the decomposition of the cohomology with
coefficients $\F$. It does not assert that $S$ is isotopic to $S_0$; and we do not know
whether $S$ and $S_0$ represent the same element of $\pi_3(X)$ up to sign, which would
mean that they determine the same decomposition of $H^2(X;\Z)$.

\subsec{Diffeomorphisms}\label{ss:diffeo}
Theorem~\ref{thm:sphere} has consequences for the diffeomorphisms of $X$. To state
them, recall that the Pontryagin square of a class $v\in V$ is an element
$\Psq(v)$ of $H^4(X;\Z/4)=\Z/4$. It is given by
\begin{equation}\label{eq:Psq}
    \Psq(\bar x) =  x\cdot x \bmod 4 ,
\end{equation}
where $\bar x$ denotes the reduction mod $2$ of a class $x\in H^2(X;\Z)$. Because the
intersection form of $X$ is even, $\Psq$ takes only the values $0$ and $2$. The
summands $V_1$ and $V_2$ are orthogonal for the intersection pairing mod $2$, and
$\Psq(v_1+v_2)=\Psq(v_1)+\Psq(v_2)$ for $v_i\in V_i$. Every diffeomorphism of $X$
preserves $\Psq$. We write $\Orth(V)$ for the group of linear automorphisms of $V$ which
preserve $\Psq$, and $\Orth(V_i)$ for the corresponding group for the restriction of
$\Psq$ to $V_i$.

\begin{theorem}\label{thm:diffeo}
Every diffeomorphism of $X$ preserves the unordered pair $\{V_1,V_2\}$. The image of
$\Diff(X)$ in $\GL(V)$ is the full stabilizer of $\{V_1, V_2\}$ in $\Orth(V)$, a group
isomorphic to
\[
    \bigl(\Orth(V_1)\times \Orth(V_2)\bigr)\rtimes \Z/2 ,
\]
in which the factor $\Z/2$ interchanges the two summands. Equivalently, every
diffeomorphism of $X$ fixes the class of $S_0$ in $\pi_3(X)\otimes\Z/2$, and the image
of $\Diff(X)$ in $\Orth(V)$ is the stabilizer of this class.
\end{theorem}

If $\varphi$ is a diffeomorphism of $X$, then the sphere $\varphi(S_0)$ decomposes $X$
into two copies of $K$, and the decomposition of $V$ which it determines is the image
of \eqref{eq:Vsplit} under the action of $\varphi$ on cohomology. So the first
assertion of Theorem~\ref{thm:diffeo} is a special case of
Theorem~\ref{thm:sphere}. The second assertion follows from the first and from what is
known about the diffeomorphisms of a K3 surface, by an algebraic argument which is
given in Section~\ref{sec:reduction}. For the formulation in terms of $\pi_3$, we use
the description of $\pi_3(X)\otimes\Z/2$ in Remark~\ref{rem:pi3}. The group $\Orth(V)$
preserves the pairing on $V$, so it acts by conjugation on the self-adjoint
endomorphisms of $V$, and hence on $\pi_3(X)\otimes\Z/2$. A diffeomorphism of $X$ acts
on $\pi_3(X)\otimes\Z/2$ through its image in $\Orth(V)$; and an element of $\Orth(V)$
fixes the class of $S_0$, which is the class of the projection onto $V_1$, if and only
if it preserves the pair $\{V_1,V_2\}$.

There is a consequence for integral cohomology. Recall that each $L_i$ is isomorphic to
the lattice $3H\oplus 2(-E_8)$, where $H$ is the hyperbolic plane. If $z\in L_1\oplus
L_2$ is a class with $z\cdot z=-2$, then the reflection
\[
    s_z(x) = x + (x\cdot z)\,z
\]
is an isometry of the intersection form of $X$.

\begin{corollary}\label{cor:reflection}
Let $z = z_1+z_2$ be a class in $L_1\oplus L_2$ with $z\cdot z=-2$. If the reflection
$s_z$ is induced by a diffeomorphism of $X$, then one of $z_1$, $z_2$ is divisible
by~$2$. In particular, this is the case if $z$ is represented by a smoothly embedded
two-sphere. Consequently the image of $\Diff(X)$ in the orthogonal group of
$H^2(X;\Z)$ is a proper subgroup.
\end{corollary}

For example, let $r\in L_1$ be a class with $r\cdot r=-2$ and let $f\in L_2$ be a
primitive class with $f\cdot f=0$. Then $z=r+f$ has square $-2$ and neither of its
components is divisible by $2$, so $s_z$ is not induced by a diffeomorphism. Note
that $s_z$, being the reflection in a class of negative square, acts trivially on a
maximal positive-definite subspace of $H^2(X;\R)$. So the constraint here is of a
different nature from the one which, for a single K3 surface, characterizes the
isometries induced by diffeomorphisms
\cite{Matumoto, Borcea, DonPoly}. The distinction between integral and mod $2$
coefficients is substantial: the reflection in the class $r+2f$ satisfies the
constraint in Corollary~\ref{cor:reflection}, and we do not decide here whether it is
induced by a diffeomorphism.

\subsec{Outline of the proof}\label{ss:outline}
The polynomial invariants of $X$ vanish, because $X$ is a connected sum of two
manifolds with $b^+>0$ \cite[Section~9.3]{DK}. The argument of this paper nevertheless
uses a moduli space of instantons on $X$: one which has dimension three and is not cut
down by geometric representatives of cohomology classes.

The first step is a reduction. Let $S$ be a sphere as in Theorem~\ref{thm:sphere}. For
a class $v\in V$ write $v = v_1+v_2 = v_1'+v_2'$ for its components in the
decompositions \eqref{eq:Vsplit} and \eqref{eq:VSsplit}. An elementary argument
(Section~\ref{sec:reduction}) reduces Theorem~\ref{thm:sphere} to the assertion that
there is no class $v$ with
\begin{equation}\label{eq:forbidden}
    \Psq(v_1)=\Psq(v_2)=2, \qquad \Psq(v_1') = \Psq(v_2')=0, \qquad v_1'\ne 0, \quad
    v_2'\ne 0.
\end{equation}
The intersection form alone does not exclude this, since $\Psq(v_1)+\Psq(v_2) =
\Psq(v_1')+\Psq(v_2')$ in any case; see Remark~\ref{rem:algebraic}.

Suppose then that $v$ satisfies \eqref{eq:forbidden}, and let $w$ be an integral lift
of $v$. We consider the moduli space $M^w_3(X,g)$ of anti-self-dual connections with
instanton number $\kappa=3$ in the adjoint bundle of a $\U(2)$ bundle with first Chern
class $w$. Its formal dimension is three. When $g$ has a long neck along $S_0$, an
instanton on $X$ is obtained by gluing instantons on the two summands. Their instanton
numbers are half-integers, because $\Psq(v_i)=2$, and they are both equal to $3/2$,
the value for which the moduli space on a K3 surface has dimension zero. By the
calculation of the invariants of K3 in \cite{KM95}, each of these two moduli spaces
has an odd number of points. A pair of such instantons can be glued using any
identification of the fibres at the two base points, so the moduli space on $X$ is a
union of an odd number of copies of the gluing parameter space $\SO(3)$. When $g$ has
a long neck along $S$, on the other hand, the conditions $\Psq(v_i')=0$ and
$v_i'\ne0$ force the instanton number on each side to be an integer no smaller than
$2$, and the moduli spaces $M^w_\kappa(X,g)$ are empty for all $\kappa\le 3$. So
\eqref{eq:forbidden} is excluded by the following result, which is the main
gauge-theoretic statement of the paper (Theorem~\ref{thm:existence}): \emph{if $w =
w_1+w_2$ with $w_i\in L_i$ and $w_i\cdot w_i\equiv 2 \pmod 4$, then for every Riemannian
metric $g$ on $X$ one of the moduli spaces $M^w_\kappa(X,g)$ with $\kappa\le 3$ is
non-empty.}

If this were false for some metric, then a generic path of metrics starting from a
metric with a long neck along $S_0$ would give a compact four-manifold $W$, the
parametrized moduli space, whose boundary is a union of an odd number $n$ of copies
of $\SO(3)$. This is not in itself a contradiction. What rules it out is the
additional structure carried by $W$, which allows us to calculate the signature of $W$
modulo $8$ in two ways, one for each summand of $X$. The two answers differ by $4n$,
and so by $4$ modulo $8$.

In more detail, let $\beta\to W$ be the base-point fibration: the $\SO(3)$ bundle
obtained by restricting the universal bundle to $\{p\}\times W$, where $p$ is a point
of $S_0$. Over each boundary component $M$ of $W$ the bundle $\beta$ has two natural
trivializations $\tau_1$ and $\tau_2$, obtained by regarding $p$ as a point of the
first summand or of the second; they differ by the tautological map from the gluing
parameter space to $\SO(3)$. There is also a natural isomorphism between the tangent
bundle of $M$ and the restriction of $\beta$. Under it, $\tau_1$ and $\tau_2$
correspond to two framings $\phi_1$ and $\phi_2$ of $M$, which are the left-invariant
and the right-invariant framings of $\SO(3)$. The argument has four ingredients.
\begin{enumerate}[label=(\alph*),leftmargin=2.2em]
\item \emph{The canonical spin structure.} For a family of connections on $X$, the
index of the family of operators $d_A^*\oplus d_A^+$ differs from the class of the
base-point bundle by an element in the image of $\KSp$
(Proposition~\ref{prop:index}). For a single K3 surface the index itself is
quaternionic \cite[Proposition~4.3]{KMK3}; the correction term on $X$ arises because
the spin bundle $S^+$ of $X$ is not trivial. So the sum of the index bundle and the
base-point bundle has a spin structure. It has only one, because the space of
connections modulo gauge is simply connected when $X$ is spin and $w$ is non-zero mod
$2$, by a theorem of Akbulut, Mrowka and Ruan \cite{AMR}; see
Lemma~\ref{lem:connected}. In particular, $TW\oplus\beta$ has a canonical spin
structure.
\item \emph{Its restriction to the boundary.} On a boundary component $M$, the bundle
$TW\oplus\beta$ is isomorphic to $\underline{\R}\oplus\beta\oplus\beta$, and the
double of any oriented bundle carries a canonical spin structure of its own.
Proposition~\ref{prop:spin} asserts that the two coincide. In other words: when
$\beta$ is trivialized by $\tau_i$, the spin structure which the canonical spin
structure induces on $M$ is that of the framing $\phi_i$, both for $i=1$ and for
$i=2$. The manifold $M$ has two spin structures, and $\tau_1$ and $\tau_2$ necessarily
induce different ones; the content of the proposition is which is which.
\item \emph{A formula for the signature.} Fix $i$. Because $v_i\ne 0$, there is a
two-sphere in the $i$th summand on which $w$ is odd, and over the product of this
sphere with $\partial W$ the universal bundle is a product, compatibly with
$\tau_i$. From this, and from (a) and (b), we deduce that
\begin{equation}\label{eq:sigma-intro}
     \sigma(W) \equiv p_1(\beta;\tau_i) + \sum_{j=1}^n h(M_j,\phi_i) \pmod 8 .
\end{equation}
Here $\sigma$ is the signature, $p_1(\beta;\tau_i)$ is the Pontryagin number of
$\beta$ relative to the trivialization $\tau_i$ on the boundary, the sum is over the
components $M_j$ of $\partial W$, and $h$ denotes the Hirzebruch defect of a framed
three-manifold (Proposition~\ref{prop:signature}). To prove \eqref{eq:sigma-intro} we
close up $W$, using spin four-manifolds bounded by the $M_j$, and to the resulting
closed manifold we apply a lemma of van der Blij and an argument with the Wu class.
\item \emph{The two framings of $\SO(3)$.} The left-invariant and right-invariant
framings of $\SO(3)$ have Hirzebruch defects $\pm1$ and $\mp1$
\cite{KirbyMelvin}. The Pontryagin numbers $p_1(\beta;\tau_1)$ and
$p_1(\beta;\tau_2)$ differ by the same amount as the defects of $\phi_1$ and $\phi_2$,
summed over the components, because the framings are related to each other in the same
way as the trivializations. So the right-hand sides of \eqref{eq:sigma-intro} for
$i=1$ and for $i=2$ differ by
\[
     2\sum_{j=1}^n \bigl( h(M_j,\phi_1) - h(M_j,\phi_2)\bigr) = 4\sum_{j=1}^n
     h(M_j,\phi_1),
\]
which is congruent to $4n$ modulo $8$ (Section~\ref{sec:obstruction}\ref{ss:proof}).
\end{enumerate}
Thus $4n\equiv 0 \pmod 8$, which is the contradiction.

The identification in (b) is the delicate point, and it is here that some discs in the
space of connections enter. A spin structure on a bundle over $M\cong\RP^3$ is
determined by its restriction to a loop $\gamma$ which generates the fundamental group
of $M$. Because the space of connections modulo gauge is simply connected, the loop
$\gamma$ bounds a disc there; and over a disc a bundle has only one spin structure,
the one defined by any framing. So the canonical spin structure can be identified on
$\gamma$, and hence on $M$, once we have a disc $D$ of connections with boundary
$\gamma$, together with framings over $D$ of the base-point bundle and of the index
bundle: what must then be done is to compare these framings, on the boundary of $D$,
with $\tau_1$ and with $\phi_1$. In Sections~\ref{sec:disc} and~\ref{sec:analysis} we
carry this out for an explicit disc. The loop $\gamma$ is obtained by rotating the
gluing parameter about an axis, and this is the same as keeping the gluing parameter
fixed while applying a circle of gauge transformations to the instanton on the second
summand. The disc is obtained by deforming that instanton to a connection which is
fixed by the circle, a reducible connection on $K_2$. The base-point bundle is framed
over the whole disc by $\tau_1$, because the connections do not change on the first
summand, and the index of the family of operators over the disc can be computed from
the action of the circle. The remaining task is to compare two framings of the tangent
bundle of the moduli space along $\gamma$: one which extends over the disc and one
which comes from the gluing parameter. This requires only the linear theory of
operators on a manifold with a long neck, together with a calculation of the
derivative of the gluing map.

\subsec{Organization and remarks}\label{ss:org}
Section~\ref{sec:reduction} contains the reduction of
Theorems~\ref{thm:sphere} and~\ref{thm:diffeo} and Corollary~\ref{cor:reflection} to
Proposition~\ref{prop:main}, which is the statement that \eqref{eq:forbidden} cannot
occur; it ends with a lemma which is needed for Proposition~\ref{prop:pieces}. In
Section~\ref{sec:moduli} we introduce the moduli spaces and state
Theorem~\ref{thm:existence}. We show there how the theorem implies
Propositions~\ref{prop:main} and~\ref{prop:pieces}, and we describe the parametrized
moduli space $W$ and the structure of its boundary. In Section~\ref{sec:spin} we construct the canonical spin
structure, state Proposition~\ref{prop:spin}, and reduce it to a statement about
discs. In Section~\ref{sec:obstruction} we prove Theorem~\ref{thm:existence}, assuming
Proposition~\ref{prop:spin}. That proposition is proved in Sections~\ref{sec:disc}
and~\ref{sec:analysis}. The analysis there is standard in kind, and we have quoted the
standard results where we could, giving proofs only for the points which are
particular to the present situation. Finally, in Section~\ref{sec:donaldson} we
compare the argument with a construction of Donaldson \cite{DonDurham}, which detects
the same gluing parameter by means of a torsion cohomology class.

We mention one related result. By a theorem of Bauer \cite{Bauer}, the stable
cohomotopy refinement of the Seiberg--Witten invariant is non-trivial for $X$, although
the Seiberg--Witten invariants themselves vanish. It would be interesting to know
whether the results of this paper can also be obtained from the Seiberg--Witten
equations.

\subsection*{Acknowledgements}
This work was funded by a grant from the Simons Foundation
[\mbox{\#14760-09}, P.B.K.] as part of the Simons Collaboration on New Structures in
Low-Dimensional Topology. PBK
thanks the Simons Foundation for arranging access to ChatGPT, and OpenAI for granting
access through its ChatGPT for Academic Researchers program. The proofs in this
paper, and the main results themselves, are due to \mbox{ChatGPT-6.3}~Astra, which
arrived at them in response to PBK's questions and drafted the manuscript. The comparison with
Donaldson's construction in Section~\ref{sec:donaldson} was suggested by PBK. The
exposition was subsequently rewritten by Claude Fable~5.2, in response to PBK's
comments.
\section{Reduction to a statement in gauge theory}\label{sec:reduction}

\subsec{The Pontryagin square}\label{ss:q}
Let $\Lambda$ be an even unimodular lattice: a free abelian group of finite rank with a
unimodular symmetric bilinear form $(x,y)\mapsto x\cdot y$ for which $x\cdot x$ is
always even. For $x\in\Lambda$, the residue of $x\cdot x$ modulo $4$ depends only on
the class $\bar x$ of $x$ in the $\F$-vector space $\Lambda/2\Lambda$, because
$(x+2y)\cdot(x+2y) = x\cdot x + 4(x\cdot y + y\cdot y)$. So there is a function
\[
    \Psq : \Lambda/2\Lambda\longrightarrow\Z/4, \qquad
    \Psq(\bar x) = x\cdot x \bmod 4 .
\]
When $\Lambda = H^2(Z;\Z)$ for a closed, oriented, simply connected four-manifold $Z$
with even intersection form, this is the Pontryagin square $H^2(Z;\F)\to
H^4(Z;\Z/4)$, and we use the same name in general. It takes only the values $0$ and
$2$, and it satisfies
\begin{equation}\label{eq:Psq-sum}
    \Psq(u+v) = \Psq(u) + \Psq(v) + 2\,(u,v),
\end{equation}
where $(\,\cdot\,,\cdot\,)$ is the reduction mod $2$ of the bilinear form, with values
in $\F$, and the last term is its image under the inclusion $2:\F\to\Z/4$. The pairing
$(\,\cdot\,,\cdot\,)$ is non-degenerate, because $\Lambda$ is unimodular, and $(u,u)=0$
for all $u$. We write $\Orth(\Lambda/2\Lambda)$ for the group of linear automorphisms
of $\Lambda/2\Lambda$ which preserve $\Psq$. By \eqref{eq:Psq-sum}, they preserve the
pairing also. If $\Psq(v)=2$, then the \emph{transvection}
\begin{equation}\label{eq:transvection}
    t_v(u) = u + (u,v)\,v
\end{equation}
belongs to this group. If $z\in\Lambda$ has $z\cdot z=-2$, then the reflection $s_z$ of
Section~\ref{sec:intro}\ref{ss:diffeo} induces the transvection $t_{\bar z}$ on
$\Lambda/2\Lambda$.

In the algebraic arguments of
Sections~\ref{sec:reduction}\ref{ss:proofsphere},
\ref{sec:reduction}\ref{ss:proofdiffeo} and~\ref{sec:reduction}\ref{ss:lemmapieces}
we shall need to treat the Pontryagin
square as a polynomial function with values in the field $\F$. Since the values of
$\Psq$ lie in $2\Z/4\Z$, we can write $\Psq = 2q$ for a function
$q:\Lambda/2\Lambda\to\F$, and \eqref{eq:Psq-sum} says that $q$ is a quadratic form
whose associated bilinear form is the pairing. So $\Orth(\Lambda/2\Lambda)$ is the
orthogonal group, in the usual sense, of a non-degenerate quadratic form over $\F$. We
shall not use $q$ elsewhere.

All of this applies to $\Lambda = H^2(Z;\Z)$ when $Z$ is a closed, oriented, simply
connected four-manifold with even intersection form, and the Pontryagin square on
$H^2(Z;\F)$ is preserved by orientation-preserving diffeomorphisms. For the manifold
$X=K_1\mathbin{\#} K_2$ we obtain the function $\Psq$ of \eqref{eq:Psq} on $V$. Its
restrictions to the orthogonal summands $V_1$ and $V_2$ are the Pontryagin squares of
the two K3 surfaces, each of which is the one arising from the K3 lattice $3H\oplus
2(-E_8)$. Every diffeomorphism of $X$ preserves orientation, because the signature of
$X$ is $-32$, so $\Diff(X)$ acts on $V$ through the group $\Orth(V)$.

The following lemma will be used twice: in the proof of Theorem~\ref{thm:diffeo},
and to choose a convenient bundle in Section~\ref{sec:moduli}.

\begin{lemma}\label{lem:lift}
Let $\Lambda$ be the lattice $3H\oplus 2(-E_8)$ and let $v\in \Lambda/2\Lambda$ be an
element with $\Psq(v)=2$. Then for every integer $m\equiv 2 \pmod 4$ there is an $x\in
\Lambda$ with $\bar x = v$ and $x\cdot x=m$. In particular, $v$ is the reduction of a
class of square $-2$, and of a class of square $-6$.
\end{lemma}

\begin{proof}
Write $\Lambda = H\oplus\Lambda'$, where $\Lambda'$ is again even and unimodular, and
let $e$, $f$ be a basis of $H$ with $e\cdot e=f\cdot f=0$ and $e\cdot f=1$. Let $x =
ae+bf+x'$ be any lift of $v$, with $x'\in \Lambda'$. We have $x\cdot x\equiv 2 \pmod 4$
because $\Psq(v)=2$. Suppose first that one of $a$, $b$ is odd, say $a$. Changing the
lift we may take $a=1$, and then replacing $b$ by $b+2j$ changes $x\cdot x$ by $4j$. So
every integer congruent to $2$ mod $4$ occurs as the square of a lift. Suppose on the
other hand that $a$ and $b$ are both even. Then we may take $a=b=0$, and $x'$ is not
divisible by $2$ in $\Lambda'$ because $v\ne 0$. By unimodularity there is a
$y\in\Lambda'$ with $x'\cdot y$ odd, and then
\[
    (x'+2y)\cdot (x'+2y) = x'\cdot x' + 4 (x'\cdot y + y\cdot y) \equiv x'\cdot x' + 4
    \pmod 8,
\]
because $y\cdot y$ is even. So, after changing the lift if necessary, we may suppose
that $x'\cdot x'\equiv m \pmod 8$. The class $2e+2jf+x'$ is then a lift of $v$ whose
square is $8j + x'\cdot x'$, and this is equal to $m$ for a suitable $j$.
\end{proof}

\subsec{The main proposition}\label{ss:main}
Let $S\subset X$ be a smoothly embedded three-sphere which decomposes $X$ as the
connected sum of two homotopy K3 surfaces $Z_1$ and $Z_2$, as in
Theorem~\ref{thm:sphere}. We orient $Z_1$ and $Z_2$ as summands of $X$. Each of them is
simply connected, and its intersection form is isomorphic to the K3 lattice $3H\oplus
2(-E_8)$: for a manifold homotopy equivalent to a K3 surface this is true up to sign,
and the sign is determined here because the signatures of $Z_1$ and $Z_2$ add up to
$-32$. So in the decomposition \eqref{eq:VSsplit} of $V$ as the orthogonal direct sum
of $V_1^S$ and $V_2^S$, the Pontryagin square of $X$ restricts to the Pontryagin
squares of $Z_1$ and $Z_2$, and the four spaces $V_1$, $V_2$, $V_1^S$ and $V_2^S$, each
with its Pontryagin square, are all isomorphic. In particular, there is an element of
$\Orth(V)$ which carries $V_i$ to $V_i^S$ for $i=1,2$.

For a class $v\in V$, we write
\[
    v = v_1+v_2 = v_1'+v_2', \qquad v_i\in V_i, \quad v_i'\in V_i^S,
\]
for its components in the two decompositions.

\begin{proposition}\label{prop:main}
Let $S\subset X$ be a smoothly embedded three-sphere which decomposes $X$ as the
connected sum of two homotopy K3 surfaces. Then there is no class $v\in V$ with
\begin{equation}\label{eq:forbidden2}
    \Psq(v_1)=\Psq(v_2)=2, \qquad \Psq(v_1') = \Psq(v_2')=0, \qquad v_1'\ne 0, \quad
    v_2'\ne 0.
\end{equation}
\end{proposition}

The proof of this proposition is by gauge theory. It is given at the end of
Section~\ref{sec:moduli}\ref{ss:neck}, where it is deduced from
Theorem~\ref{thm:existence}.

\begin{remark}\label{rem:algebraic}
The conditions \eqref{eq:forbidden2} are not excluded by the algebra. To see this, let
$e_1,f_1$ and $e_2,f_2$ be standard bases for two hyperbolic summands of $L_1$, let
$e',f'$ be a standard basis for a hyperbolic summand of $L_2$, and let $z =
(e_1-f_1)+e'$, a class of square $-2$. Consider the decomposition of $V$ into the
subspaces $t(V_1)$ and $t(V_2)$, where $t=t_{\bar z}$, and let $v$ be the reduction of
$(e_2-f_2) + (e'+f')$. Then $\Psq(v_1)=\Psq(v_2)=2$. Since $(v,\bar z)=1$ we have
$t(v)= v+\bar z$, and so the components of $v$ in the new decomposition are
\[
    t\bigl(\overline{e_2-f_2} + \overline{e_1-f_1}\bigr) \quad\text{and}\quad
    t\bigl(\bar f'\bigr).
\]
Both are non-zero, and $\Psq$ vanishes on both. So the content of
Proposition~\ref{prop:main} is that a decomposition of this sort does not arise from an
embedded sphere. The class $z$ here is of the type considered after
Corollary~\ref{cor:reflection}.
\end{remark}

\subsec{Proof of Theorem~\ref{thm:sphere}}\label{ss:proofsphere}
We assume Proposition~\ref{prop:main}. Two elementary facts about functions on vector
spaces over $\F$ are needed.

\begin{lemma}\label{lem:RM}
Let $f:\F^n\to\F$ be a function given by a polynomial of degree at most $d$. If $f$
is not identically zero, then it takes the value $1$ at no fewer than $2^{n-d}$
points.
\end{lemma}

\begin{proof}
This is the statement that the Reed--Muller code of order $d$ and length $2^n$ has
minimum distance $2^{n-d}$ \cite[Chapter~13, Theorem~3]{MS}. For the reader's
convenience we recall the argument. Using the relation $x_j^2 = x_j$, write $f$ as a
sum of distinct square-free monomials, and choose one of them, $\prod_{j\in I} x_j$,
of largest degree. If the variables $x_j$ with $j\notin I$ are assigned any values, the
resulting function of the remaining variables is a square-free polynomial in which
$\prod_{j\in I}x_j$ still has coefficient $1$. So it is a non-zero function, and takes
the value $1$ somewhere. This gives at least $2^{n-|I|}$ points where $f=1$.
\end{proof}

\begin{lemma}\label{lem:nullcone}
Let $(U,q)$ be a non-degenerate quadratic space over $\F$ of dimension $2m\ge 4$
which contains a totally singular subspace of dimension $m$, and let $\cN = q^{-1}(0)$.
If $f:U\to\F$ is a polynomial function of degree at most two which vanishes on $\cN$,
then either $f=0$ or $f=q$.
\end{lemma}

\begin{proof}
The hypothesis means that there are coordinates $x_1,y_1,\dots,x_m,y_m$ on $U$ in
which $q = \sum_j x_j y_j$. Write $f$ as a square-free polynomial of degree at most two
in these coordinates. Because $f$ vanishes at the origin and at the vectors of the
corresponding basis, all of which lie in $\cN$, it has no constant or linear terms. The
sum of two basis vectors belongs to $\cN$ unless the two are dual to $x_j$ and $y_j$
for the same $j$. So the only monomials that can occur in $f$ are the products
$x_jy_j$, and we can write $f=\sum_j c_j x_jy_j$. Finally, for $j\ne l$, the sum of the
four basis vectors dual to $x_j$, $y_j$, $x_l$, $y_l$ is in $\cN$, which gives
$c_j+c_l=0$. So the coefficients $c_j$ are all equal.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sphere}]
Let $q:V\to\F$ be the quadratic form with $\Psq=2q$, as in
Section~\ref{sec:reduction}\ref{ss:q}. Let $q_i$ and $q_i'$ be the quadratic functions
on $V$ defined by $q_i(v)=q(v_i)$ and $q_i'(v) = q(v_i')$, so that $q = q_1+q_2 =
q_1'+q_2'$. Let $\cN=q^{-1}(0)$, and consider the two subsets
\[
    A = \{\, v\in\cN : q_1(v)=1 \,\}, \qquad
    A' = \{\, v\in\cN : q_1'(v)=1 \,\} .
\]
Thus $A$ consists of the classes $v$ with $\Psq(v_1)=\Psq(v_2)=2$, and $A'$ of those
with $\Psq(v_1')=\Psq(v_2')=2$. If $v$ belongs to $A$ but not to $A'$, then
$\Psq(v_1')=\Psq(v_2')=0$, so by Proposition~\ref{prop:main} one of $v_1'$, $v_2'$ is
zero. Thus $A\setminus A'$ is contained in $V_1^S\cup V_2^S$, a set with fewer than
$2^{23}$ elements. On the other hand, $A\setminus A'$ is the set where the function
$(1+q)\,q_1\,(1+q_1')$ is equal to $1$. This function is a polynomial of degree at most
$6$ on a vector space of dimension $44$, so by Lemma~\ref{lem:RM} it either vanishes
identically or takes the value $1$ at no fewer than $2^{38}$ points. It follows that
$A\subset A'$. As we noted in Section~\ref{sec:reduction}\ref{ss:main}, there is an
element of $\Orth(V)$ carrying $V_i$ to $V_i^S$; it carries $A$ to $A'$, so these two
sets have the same number of elements and are therefore equal.

We have shown that the quadratic function $q_1+q_1'$ vanishes on $\cN$. The quadratic
space $(V,q)$ satisfies the hypothesis of Lemma~\ref{lem:nullcone}, because the graph
of an isometry $V_1\to V_2$ is a totally singular subspace of dimension $22$. So
$q_1+q_1'$ is either $0$ or $q$; that is, $q_1'$ is equal either to $q_1$ or to
$q_2$. Now $V_2^S$ can be recovered from $q_1'$: it is the set of all $u\in V$ such
that $q_1'(u+v)=q_1'(v)$ for all $v$. In the same way, $V_2$ is determined by $q_1$
and $V_1$ by $q_2$. So $V_2^S$ is either $V_2$ or $V_1$, and $V_1^S$ is its
orthogonal complement.
\end{proof}

\subsec{Proof of Theorem~\ref{thm:diffeo}}\label{ss:proofdiffeo}
The first assertion follows from Theorem~\ref{thm:sphere}, as explained in the
introduction. For the second assertion, we need the following classical fact
(see \cite{Dieudonne}), whose proof we include because it is short.

\begin{lemma}\label{lem:transvections}
Let $(U,q)$ be a non-degenerate quadratic space over $\F$ of dimension $2m\ge 6$. Then
the orthogonal group $\Orth(U,q)$ is generated by the transvections $t_v$ with
$q(v)=1$.
\end{lemma}

\begin{proof}
Let $G$ be the subgroup generated by the transvections, and let $\Omega$ be the set of
vectors $v$ with $q(v)=1$. If $a,b\in \Omega$ and $(a,b)=1$, then $a+b\in\Omega$ and
$t_{a+b}(a)=b$. If $a$ and $b$ are distinct elements of $\Omega$ with $(a,b)=0$, then
there is a $c\in \Omega$ with $(a,c)=(b,c)=1$: the vectors satisfying the two linear
conditions form an affine subspace parallel to $\{a,b\}^\perp$, and if $q$ were zero
on it then the bilinear form would vanish on $\{a,b\}^\perp$, which has dimension
$2m-2>m$. So $G$ acts transitively on $\Omega$.

Fix $e\in\Omega$. The stabilizer of $e$ in $\Orth(U,q)$ acts on the symplectic vector
space $e^\perp/\langle e\rangle$. Each non-zero element of this quotient has exactly
one representative $v\in e^\perp$ with $q(v)=1$, because $q(v+e)=q(v)+1$ for $v\in
e^\perp$, and $t_v$ then fixes $e$ and induces the symplectic transvection in the
class of $v$. Since the symplectic group is generated by its transvections, the
stabilizer of $e$ in $G$ maps onto the symplectic group of $e^\perp/\langle e\rangle$.
Finally, let $h\in \Orth(U,q)$ fix $e$ and act trivially on $e^\perp/\langle e\rangle$.
By the uniqueness of the representatives just mentioned, $h$ fixes $e^\perp$
pointwise. So for a vector $x$ with $(x,e)=1$ we have $h(x)-x\in (e^\perp)^\perp
=\langle e\rangle$, and $h$ is either the identity or $t_e$. This shows that the
stabilizer of $e$ in $\Orth(U,q)$ is contained in $G$, and the lemma follows.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:diffeo}]
Since diffeomorphisms preserve $\Psq$, the image of $\Diff(X)$ in $\GL(V)$ is contained
in the stabilizer of $\{V_1,V_2\}$ in $\Orth(V)$. This stabilizer is generated by
$\Orth(V_1)\times \Orth(V_2)$ together with any one element which interchanges $V_1$
and $V_2$. We must show that these are all realized.

It is known that an isometry of $H^2(K;\Z)$ is induced by a diffeomorphism of the K3
surface $K$ if it preserves the orientation of the maximal positive-definite subspaces
of $H^2(K;\R)$ \cite{Matumoto, Borcea}; see also \cite{BaragliaKonno}. This applies to
the reflection $s_z$ in a class $z$ with $z\cdot z=-2$. A diffeomorphism of $K_i$ is
isotopic to one which is the identity on a ball, and the latter extends by the identity
to a diffeomorphism of $X$. So for every $z\in L_i$ with $z\cdot z=-2$, the
transvection $t_{\bar z}$ of $V_i$, extended by the identity on the other summand, is
induced by a diffeomorphism of $X$. By Lemma~\ref{lem:lift} these are all the
transvections $t_v$ with $v\in V_i$ and $\Psq(v)=2$, and by
Lemma~\ref{lem:transvections}, applied to the quadratic form $q$ with $\Psq=2q$, they
generate $\Orth(V_i)$. Finally, if the connected sum is formed symmetrically, from two
copies of the same pair $(K,p)$ and with a reflection of $S^3$ as the gluing map, then
the involution which exchanges the two copies is a diffeomorphism of $X$ interchanging
$V_1$ and $V_2$.
\end{proof}

\subsec{Proof of Corollary~\ref{cor:reflection}}\label{ss:proofcor}
Suppose that $s_z$ is induced by a diffeomorphism. Its action on $V$ is the
transvection $t_{\bar z}$, and $\bar z=\bar z_1+\bar z_2$. Suppose that $\bar z_1$ and
$\bar z_2$ are both non-zero, and choose $x\in V_1$ with $(x,\bar z_1)=1$. Then
\[
    t_{\bar z}(x) = (x+\bar z_1) + \bar z_2 .
\]
The component $\bar z_2$ in $V_2$ is non-zero, and so is the component $x+\bar z_1$
in $V_1$, because $(x+\bar z_1,\bar z_1)=1$. So $t_{\bar z}(V_1)$ is neither $V_1$ nor
$V_2$, which contradicts Theorem~\ref{thm:diffeo}. Hence one of $z_1$, $z_2$ is
divisible by $2$.

If $z$ is represented by a smoothly embedded two-sphere $\Sigma$, then a tubular
neighbourhood of $\Sigma$ is a copy of the unit disc bundle in $T^*S^2$, and the Dehn
twist is a diffeomorphism supported in this neighbourhood which acts as the antipodal
map on $\Sigma$. Its action on $H^2(X;\Z)$ is the reflection $s_z$. The last assertion
of the corollary follows from the example given after its statement. \qed

\subsec{A lemma on orthogonal decompositions}\label{ss:lemmapieces}
The following lemma will be used in the proof of Proposition~\ref{prop:pieces}, in
Section~\ref{sec:moduli}\ref{ss:pieces}. As before, we write $v=v_1+v_2$ for the
components of a class $v\in V$ in the decomposition \eqref{eq:Vsplit}.

\begin{lemma}\label{lem:pieces}
Let $V=U_1\oplus U_2$ be a decomposition of $V$ as the orthogonal direct sum of two
non-zero subspaces. Then there is a class $v\in V$ with $\Psq(v_1)=\Psq(v_2)=2$ which
belongs neither to $U_1$ nor to $U_2$.
\end{lemma}

\begin{proof}
Let $q$ be the quadratic form with $\Psq=2q$, let $\Omega_i\subset V_i$ be the set of
elements $a$ with $q(a)=1$, and let $\Omega\subset V$ be the set of all sums $a_1+a_2$
with $a_i\in\Omega_i$. We must show that $\Omega$ is not contained in $U_1\cup U_2$.
We shall use three properties of $\Omega_i$:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item if $a,b\in\Omega_i$ and $(a,b)=1$, then $a+b\in\Omega_i$;
\item if $a$ and $b$ are distinct elements of $\Omega_i$ with $(a,b)=0$, then there is
a $c\in\Omega_i$ with $(a,c)=(b,c)=1$;
\item the set $\Omega_i$ spans $V_i$.
\end{enumerate}
The first two were established in the first paragraph of the proof of
Lemma~\ref{lem:transvections}, which applies to the quadratic space $V_i$ because its
dimension is $22$. For the third, let $y$ be a non-zero element of $V_i$ with
$q(y)=0$. The form $q$ does not vanish identically on the hyperplane
$y^\perp\subset V_i$: if it did, then the pairing would vanish on $y^\perp$, and this
is impossible because $y^\perp$ has dimension $21$, while a subspace of $V_i$ on which
the pairing vanishes has dimension at most $11$. So there is an $a\in\Omega_i$ with
$(a,y)=0$. Then $a+y$ also belongs to $\Omega_i$, and $y=a+(a+y)$.

Suppose now that $\Omega\subset U_1\cup U_2$. No element of $\Omega$ is zero, so each
belongs to exactly one of the two subspaces; and since $U_1$ and $U_2$ are orthogonal,
two elements $u$, $u'$ of $\Omega$ with $(u,u')=1$ belong to the same one. If
$a,b\in\Omega_1$ have $(a,b)=1$ and $c\in\Omega_2$, then $(a+c,b+c)=1$. So it follows
from~(2) that $a+c$ and $b+c$ belong to the same subspace $U_j$ for all $a,b\in
\Omega_1$ and all $c\in\Omega_2$. The same is true with the roles of $\Omega_1$ and
$\Omega_2$ reversed. Hence $\Omega$ is contained in one of the two subspaces, say
$\Omega\subset U_1$. By~(3), and because the pairing on $V_1$ is non-degenerate,
there are elements $a,b\in\Omega_1$ with $(a,b)=1$. For
any $c\in\Omega_2$, the three elements $a+c$, $b+c$ and $(a+b)+c$ belong to $\Omega$,
by~(1), and their sum is $c$. So $\Omega_2\subset U_1$, and in the same way
$\Omega_1\subset U_1$. By~(3) again, $U_1=V$ and $U_2=0$, contrary to hypothesis.
\end{proof}
\section{The moduli spaces}\label{sec:moduli}

\subsec{Conventions}\label{ss:conv}
Our conventions follow \cite{KM95} and \cite{DK}. Let $Z$ be a closed, oriented,
simply connected Riemannian four-manifold. Given a class $w\in H^2(Z;\Z)$, let $E\to
Z$ be a $\U(2)$ bundle with $c_1(E)=w$, and let $\g_E$ be the bundle of trace-free,
skew-hermitian endomorphisms of $E$. This is a bundle of Lie algebras with fibre
$\mathfrak{su}(2)$, or equivalently an oriented Euclidean three-plane bundle, and
\[
    w_2(\g_E) = \bar w, \qquad p_1(\g_E) = w\cdot w - 4 c_2(E).
\]
The \emph{instanton number} of $E$ is
\begin{equation}\label{eq:kappa}
    \kappa = c_2(E)[Z] - \tfrac14 (w\cdot w) = -\tfrac14\, p_1(\g_E)[Z] .
\end{equation}
The bundle $\g_E$ is determined up to isomorphism by $\bar w$ and $\kappa$
\cite{DoldWhitney}. From \eqref{eq:kappa} we see that $\kappa\equiv -\frac14(w\cdot w)$
mod $1$. When the intersection form of $Z$ is even, this says that $4\kappa\equiv
-\Psq(\bar w)$ mod $4$, where $\Psq$ is the Pontryagin square of
Section~\ref{sec:reduction}\ref{ss:q}. That is,
\begin{equation}\label{eq:kappa-parity}
    \kappa\in\Z \ \text{ if } \Psq(\bar w)=0, \qquad
    \kappa\in\tfrac12+\Z \ \text{ if } \Psq(\bar w)=2 .
\end{equation}

Let $\cA$ be the space of connections in $\g_E$, and let $\cG$ be the group of unitary
automorphisms of $E$ of determinant one, which acts on $\cA$ through the quotient
$\cG/\{\pm1\}$. Because $Z$ is simply connected, $\cG/\{\pm1\}$ is the group of all
automorphisms of the $\SO(3)$ bundle $\g_E$. A connection is \emph{irreducible} if its
stabilizer in $\cG$ is $\{\pm1\}$, and we write $\cB^* = \cA^*/\cG$ for the space of
irreducible connections modulo gauge. For a metric $g$ on $Z$, we write
\[
     M^w_\kappa(Z,g) \subset \cA/\cG
\]
for the moduli space of anti-self-dual connections, the solutions of $F_A^+=0$. For any
$A\in\cA$ there is the operator
\begin{equation}\label{eq:DA}
    \cD_A = d_A^*\oplus d_A^+ : \Omega^1(Z;\g_E)\longrightarrow
    \Omega^0(Z;\g_E)\oplus\Omega^+(Z;\g_E),
\end{equation}
whose index is
\begin{equation}\label{eq:dim}
    \ind \cD_A = 8\kappa - 3\,(1+b^+(Z)) .
\end{equation}
We say that an anti-self-dual connection $A$ is \emph{regular} if $\cD_A$ is
surjective. A regular connection is irreducible, and the regular points of
$M^w_\kappa(Z,g)$ form a smooth manifold of dimension \eqref{eq:dim}, whose tangent
space at $[A]$ is the kernel of $\cD_A$.

Over $Z\times\cB^*$ there is the universal $\SO(3)$ bundle
$\PP=(\g_E\times\cA^*)/\cG$, which carries a tautological family of connections in the
$Z$ directions \cite[Section~5.1]{DK}. It has the following property. Let $\g\to Z\times
B$ be an $\SO(3)$ bundle whose restriction to each slice $Z\times\{b\}$ is isomorphic to
$\g_E$, and let $\{A_b\}_{b\in B}$ be a family of irreducible connections in the
restrictions. Then there is a map $f:B\to\cB^*$, given by $b\mapsto [A_b]$, and a
canonical isomorphism
\begin{equation}\label{eq:universal}
     \g \cong (1\times f)^*\,\PP
\end{equation}
which respects the connections. The isomorphism is canonical because irreducible
connections have no automorphisms in $\cG/\{\pm1\}$. For a base point $p\in Z$, the
restriction of $\PP$ to $\{p\}\times\cB^*$ is the \emph{base-point fibration}, which we
regard as an oriented three-plane bundle $\beta\to\cB^*$.

We recall some standard facts about these moduli spaces; see
\cite[Sections~4.3 and~4.4]{DK} and \cite{FU}.

\begin{proposition}\label{prop:standard}
Suppose that $b^+(Z)\ge 1$ and that $\bar w\ne 0$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item\label{it:flat} There are no flat connections in $\g_E$, so $M^w_\kappa(Z,g)$ is
empty unless $\kappa>0$.
\item\label{it:generic} For a generic metric $g$, every moduli space $M^w_\kappa(Z,g)$
consists of regular connections; in particular, it is empty if \eqref{eq:dim} is
negative. The same is true for a generic metric among those which agree with a given
metric outside a given non-empty open subset of $Z$.
\item\label{it:compact} Let $g_m\to g$ be a convergent sequence of metrics and let
$[A_m]\in M^w_\kappa(Z,g_m)$. Then either a subsequence of $[A_m]$ converges to a point
of $M^w_\kappa(Z,g)$, or $M^w_{\kappa'}(Z,g)$ is non-empty for some $\kappa'<\kappa$
with $\kappa-\kappa'\in\Z$. In particular, $M^w_\kappa(Z,g)$ is compact if the moduli
spaces $M^w_{\kappa'}(Z,g)$ with $\kappa'<\kappa$ are empty.
\item\label{it:path} Suppose that $b^+(Z)\ge 2$, and let $g_0$, $g_1$ be metrics for
which the moduli spaces $M^w_{\kappa'}(Z,g_i)$ with $\kappa'\le\kappa$ consist of
regular connections. Then for a generic path of metrics $g_r$ from $g_0$ to $g_1$ which
is constant near its ends, the parametrized moduli spaces
\[
     \bigl\{\, (r,[A]) : r\in[0,1],\ [A]\in M^w_{\kappa'}(Z,g_r)\,\bigr\}, \qquad
     \kappa'\le\kappa,
\]
are smooth manifolds with boundary, of dimension one more than \eqref{eq:dim}, and are
empty when that number is negative. They are cut out transversely, in the sense that at
each point $(r,[A])$ the operator
\begin{equation}\label{eq:param-op}
     (a,\lambda) \longmapsto \cD_A a + \lambda\,\bigl(0,\dot\pi_r F_A\bigr), \qquad
     \Omega^1(Z;\g_E)\oplus\R\longrightarrow \Omega^0(Z;\g_E)\oplus\Omega^+(Z;\g_E),
\end{equation}
is surjective, and its kernel is the tangent space. Here $\cD_A$ is formed with the
metric $g_r$, and $\dot\pi_r$ is the derivative with respect to $r$ of the projection
of two-forms onto the $g_r$-self-dual forms.
\end{enumerate}
\end{proposition}

\subsec{The bundles and the main theorem}\label{ss:bundles}
We return to the manifold $X=K_1\mathbin{\#} K_2$. For the remainder of
Sections~\ref{sec:moduli}--\ref{sec:analysis} we fix classes $w_i\in L_i$ with
\[
     w_i\cdot w_i\equiv 2 \pmod 4, \qquad i=1,2,
\]
and we put $w=w_1+w_2$. Since the moduli spaces depend only on the reduction of $w$ mod
$2$, Lemma~\ref{lem:lift} allows us to suppose that $w_i\cdot w_i=-6$, and we shall do
so. Let $\cL_i\to K_i$ be the line bundle with $c_1(\cL_i)=w_i$, and let
$E_i=\underline{\C}\oplus\cL_i$. Then $c_2(E_i)=0$, so $\kappa(E_i)=3/2$, and
\begin{equation}\label{eq:gsplit}
     \g_{E_i} = \underline{\R}\oplus \cL_i .
\end{equation}
The splitting \eqref{eq:gsplit} is not preserved by the instantons that we shall
consider. Its role is to supply a circle of gauge transformations of $\g_{E_2}$, which
will be used in Section~\ref{sec:disc}. Let $E\to X$ be the $\U(2)$ bundle obtained
from $E_1$ and $E_2$, so that $c_1(E)=w$ and $\kappa(E)=3$. Since $b^+(K_i)=3$ and
$b^+(X)=6$, the formula \eqref{eq:dim} gives
\[
     \dim M^{w_i}_{3/2}(K_i) = 0, \qquad \dim M^w_3(X) = 3 .
\]
Note that $\Psq(\bar w)=\Psq(\bar w_1)+\Psq(\bar w_2)=0$ in $\Z/4$, so the instanton
numbers of bundles with first Chern class $w$ on $X$ are integers, by
\eqref{eq:kappa-parity}.

\begin{theorem}\label{thm:existence}
For every Riemannian metric $g$ on $X$, at least one of the moduli spaces
$M^w_\kappa(X,g)$ with $\kappa\in\{1,2,3\}$ is non-empty.
\end{theorem}

The proof of this theorem occupies the rest of the paper. In the remainder of this
section we show how it implies Proposition~\ref{prop:main}, and we set up the proof by
describing the moduli space $M^w_3(X,g)$ for a metric with a long neck, and the
parametrized moduli space of a path of metrics.

\subsec{Stretching the neck}\label{ss:neck}
Fix points $p_i\in K_i$ and metrics $g_i$ on $K_i$ which are flat near $p_i$ and
are generic, in the sense that the conclusion of
Proposition~\ref{prop:standard}\ref{it:generic} holds. Let $K_i^+$ denote the manifold
$K_i\setminus\{p_i\}$ with the metric obtained from $g_i$ by a conformal change which
makes a punctured neighbourhood of $p_i$ isometric to a half-cylinder
$[0,\infty)\times S^3$, where $S^3$ is the round unit sphere. We write $s_i$, or just
$s$, for the coordinate on $[0,\infty)$, and $K_i^\circ$ for the complement of the open
half-cylinder. Because the anti-self-duality equation is conformally invariant, and
because of Uhlenbeck's theorem on removable singularities, the anti-self-dual
connections of finite energy on $K_i^+$ are the same as the anti-self-dual connections
on $(K_i,g_i)$.

For $T>0$, let $X_T$ be the Riemannian manifold obtained from the two pieces
$\{s_i\le 2T\}\subset K_i^+$ by identifying the cylinders $[0,2T]\times S^3$ by the map
$(s_1,y)\mapsto (2T-s_1,\bar y)$, where $y\mapsto\bar y$ is an orientation-reversing
isometry of $S^3$. Thus
\[
     X_T = K_1^\circ \cup \bigl([-T,T]\times S^3\bigr) \cup K_2^\circ ,
\]
where the coordinate on the neck is $t = s_1 - T = T-s_2$. The manifold $X_T$ is a copy
of $X$ in which $S_0$ is the sphere $\{0\}\times S^3$, and we write $g_T$ for its
metric. We can make the same construction for any smoothly embedded three-sphere
$S\subset X$ for which the manifolds $Z_1$ and $Z_2$ of
Section~\ref{sec:intro}\ref{ss:results} both have $b^+\ge 1$, starting from generic
metrics on $Z_1$ and $Z_2$ which are flat near the centres of the two balls. We write
$Z_i^+$ for the corresponding manifolds with cylindrical ends, and $g_T^S$ for the
resulting metric on $X$, which has a neck of length $2T$ along $S$. This applies in
particular to a sphere $S$ as in Theorem~\ref{thm:sphere}, for which $Z_1$ and $Z_2$
are homotopy K3 surfaces.

\begin{lemma}\label{lem:threehalves}
Let $Z$ be a closed, simply connected four-manifold with even intersection form and
$b^+(Z)=3$, equipped with a generic metric $g$, and let $w'\in H^2(Z;\Z)$ be a class
with $\bar w'\ne 0$. If $M^{w'}_\kappa(Z,g)$ is non-empty, then $\kappa\ge 3/2$, and
indeed $\kappa\ge 2$ if $\Psq(\bar w')=0$.
\end{lemma}

\begin{proof}
By Proposition~\ref{prop:standard}\ref{it:generic} the dimension $8\kappa-12$ is
non-negative. The last clause follows from \eqref{eq:kappa-parity}.
\end{proof}

\begin{proposition}\label{prop:neck}
Let $w=w_1+w_2$ be as above.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item\label{it:neckS} Let $S$ be a sphere as in Theorem~\ref{thm:sphere}, and suppose
that the components $v_1'$, $v_2'$ of $\bar w$ in the decomposition \eqref{eq:VSsplit}
are both non-zero and satisfy $\Psq(v_1')=\Psq(v_2')=0$. Then there is a $T_0$ such
that
$M^w_\kappa(X,g_T^S)$ is empty for all $\kappa\le 3$ and all $T\ge T_0$.
\item\label{it:neckempty} There is a $T_0$ such that $M^w_\kappa(X,g_T)$ is empty
for all $\kappa<3$ and all $T\ge T_0$.
\item\label{it:necklimit} If $T_m\to\infty$ and $[A_m]\in M^w_3(X,g_{T_m})$, then after
passing to a subsequence and applying gauge transformations, the connections $A_m$
converge in $C^\infty$ on compact subsets of $K_1^+$ and of $K_2^+$ to anti-self-dual
connections $A_1$ and $A_2$ which represent points of $M^{w_1}_{3/2}(K_1,g_1)$ and
$M^{w_2}_{3/2}(K_2,g_2)$.
\end{enumerate}
\end{proposition}

\begin{proof}
Let $[A_m]\in M^w_\kappa(X,g_{T_m})$ with $T_m\to\infty$. By Uhlenbeck's compactness
theorem and the removable singularities theorem, we can pass to a subsequence so that,
after gauge transformations, the connections $A_m$ converge on compact subsets of the
complement of a finite set in $K_i^+$, for $i=1,2$, to an anti-self-dual connection
which extends to a bundle $E_i'\to K_i$; see \cite[Sections~4.4 and~7.3]{DK}. The
bundle $\g_{E_i'}$ is isomorphic to $\g_E$ on the complement of a finite set in
$K_i^\circ$, so $w_2(\g_{E_i'})=\bar w_i$. The energy of the limit cannot exceed
that of the connections $A_m$, so
\begin{equation}\label{eq:energy}
     \kappa(E_1')+\kappa(E_2')\le \kappa .
\end{equation}
Now $\bar w_i$ is non-zero and $\Psq(\bar w_i)=2$, so by Lemma~\ref{lem:threehalves}
and \eqref{eq:kappa-parity} we have $\kappa(E_i')\ge 3/2$ for $i=1,2$. So $\kappa\ge3$,
which proves \ref{it:neckempty}. If $\kappa=3$, then equality holds in
\eqref{eq:energy} and $\kappa(E_i')=3/2$. Then no energy is lost in the limit, either
at points of $K_i^+$ or on the neck, and \ref{it:necklimit} follows. The argument
for \ref{it:neckS} is the same, applied to the manifolds $Z_i$. These satisfy the
hypotheses of Lemma~\ref{lem:threehalves}, because they are homotopy K3 surfaces; see
Section~\ref{sec:reduction}\ref{ss:main}. In this case the lemma gives instanton
numbers at least $2$ for both limiting connections, and \eqref{eq:energy} is violated
if $\kappa\le3$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:main}, assuming
Theorem~\ref{thm:existence}]
Suppose that $v$ satisfies \eqref{eq:forbidden2}. Let $w_i\in L_i$ be a lift of
$v_i$. Then $w_i\cdot w_i\equiv 2 \pmod 4$, because $\Psq(v_i)=2$, and $w=w_1+w_2$ is
a lift of $v$. By Proposition~\ref{prop:neck}\ref{it:neckS} the moduli spaces
$M^w_\kappa(X,g_T^S)$ are empty for all $\kappa\le 3$ when $T$ is large. This
contradicts Theorem~\ref{thm:existence}.
\end{proof}

\subsec{Proof of Proposition~\ref{prop:pieces}}\label{ss:pieces}
We again assume Theorem~\ref{thm:existence}. Let $S\subset X$ be a smoothly embedded
three-sphere, let $Z_1$ and $Z_2$ be the closed manifolds obtained from the two
components of $X\setminus S$, as in Section~\ref{sec:intro}\ref{ss:results}, and
suppose that both have non-zero second homology. The manifolds $Z_i$ are simply
connected, by van Kampen's theorem. Their intersection forms are even and unimodular,
because the orthogonal direct sum of the two is the intersection form of $X$, and for
the same reason
\[
     b^+(Z_1)+b^+(Z_2) = 6, \qquad \sigma(Z_1)+\sigma(Z_2) = -32 .
\]
The summands $V_1^S$ and $V_2^S$ in \eqref{eq:VSsplit} are both non-zero, and the
Pontryagin square of $X$ restricts to them as the Pontryagin squares of $Z_1$ and
$Z_2$. We must show that the intersection form of each $Z_i$ is isomorphic to
$3H\oplus 2(-E_8)$, the form of a K3 surface. This is sufficient, because two closed,
simply connected four-manifolds with isomorphic intersection forms are homotopy
equivalent, by a theorem of Whitehead \cite{Whitehead49}; see \cite{Milnor}. The
proof has three steps.

\emph{Step 1: neither form is definite.} By Donaldson's theorem
\cite[Theorem~A]{Don86}, if the intersection form of a closed, simply connected,
smooth four-manifold is definite, then it is diagonalizable over the integers. A
non-zero diagonalizable form is odd. So the intersection forms of $Z_1$ and $Z_2$,
which are even and non-zero, are indefinite. In particular, $1\le b^+(Z_i)\le 5$.

\emph{Step 2: $b^+(Z_1)=b^+(Z_2)=3$.} By Lemma~\ref{lem:pieces}, applied to the
decomposition \eqref{eq:VSsplit}, there is a class $v\in V$ with
$\Psq(v_1)=\Psq(v_2)=2$ whose components $v_1'\in V_1^S$ and $v_2'\in V_2^S$ are both
non-zero. As in the proof of Proposition~\ref{prop:main}, let $w_i\in L_i$ be a lift of
$v_i$ and let $w=w_1+w_2$. Because $b^+(Z_i)\ge 1$, we have the metrics $g_T^S$ of
Section~\ref{sec:moduli}\ref{ss:neck}. By Theorem~\ref{thm:existence}, for each $T$
there is a $\kappa\in\{1,2,3\}$ for which $M^w_\kappa(X,g_T^S)$ is non-empty. So we can
find a $\kappa\le 3$, a sequence $T_m\to\infty$ and connections $[A_m]\in
M^w_\kappa(X,g^S_{T_m})$. We now argue as in the proof of
Proposition~\ref{prop:neck}. After passing to a subsequence and applying gauge
transformations, the connections $A_m$ converge on compact subsets of the complement
of a finite set in $Z_i^+$, for $i=1,2$, to an anti-self-dual connection which
extends to a bundle $E_i'\to Z_i$ with $w_2(\g_{E_i'})=v_i'$, and
\[
     \kappa(E_1')+\kappa(E_2')\le\kappa\le 3 .
\]
The metric on $Z_i$ is generic and $v_i'$ is non-zero, so
Proposition~\ref{prop:standard}\ref{it:generic} tells us that the moduli space on
$Z_i$ to which the limit belongs has non-negative formal dimension: that is,
\[
     8\,\kappa(E_i') \ge 3\,\bigl(1+b^+(Z_i)\bigr), \qquad i=1,2 .
\]
The sum of the two right-hand sides is $24$. So $\kappa(E_1')+\kappa(E_2')\ge 3$, and
equality must hold in all three inequalities; in particular, $8\kappa(E_i') =
3(1+b^+(Z_i))$. On the other hand, $2\kappa(E_i')$ is an integer, by
\eqref{eq:kappa-parity}. So $1+b^+(Z_i)$ is divisible by $4$, and since $1\le
b^+(Z_i)\le 5$ we have $b^+(Z_i)=3$.

\emph{Step 3: $\sigma(Z_1)=\sigma(Z_2)=-16$.} The manifolds $Z_i$ are spin, because they
are simply connected and their intersection forms are even. Furuta's theorem
\cite{Furuta} states that a closed, smooth spin four-manifold $Z$ with indefinite
intersection form satisfies
\[
     b_2(Z)\ge \tfrac{10}{8}\,|\sigma(Z)| + 2 .
\]
For $Z=Z_i$ we have $b_2(Z_i) = 2b^+(Z_i)-\sigma(Z_i) = 6-\sigma(Z_i)$, and the
inequality therefore gives $\sigma(Z_i)\ge -16$. The two signatures have sum $-32$, so
both are equal to $-16$, and $b_2(Z_i)=22$. An indefinite, even, unimodular form is
determined up to isomorphism by its rank and signature \cite[Chapter~V]{Serre}. So the
intersection forms of $Z_1$ and $Z_2$ are both isomorphic to $3H\oplus 2(-E_8)$. \qed

\subsec{Gluing}\label{ss:gluing}
By Lemma~\ref{lem:threehalves} and
Proposition~\ref{prop:standard}\ref{it:compact}, the moduli space
$M^{w_i}_{3/2}(K_i,g_i)$ is a compact manifold of dimension zero. Let $n_i$ be the
number of its points. Counted with signs, the number of points is the invariant
$D^{w_i}_{K_i}(1)$ of \cite{KM95}, and this is $-1$ for the standard homology
orientation of the K3 surface \cite[Lemma~7.9]{KM95}. In particular,
\begin{equation}\label{eq:odd}
     n_1 \text{ and } n_2 \text{ are odd.}
\end{equation}

Let $A_1$ and $A_2$ be anti-self-dual connections representing points of these two
moduli spaces. They are regular, so the operators $\cD_{A_i}$ on $K_i$ are invertible.
We regard $A_i$ as a connection on $K_i^+$. Let $\g_i$ denote the fibre of $\g_{E_i}$
at $p_i$, an oriented three-dimensional Euclidean space. Parallel transport along the
radial geodesics from $p_i$ trivializes $\g_{E_i}$ on the end of $K_i^+$,
\begin{equation}\label{eq:radial}
     \g_{E_i}\big|_{[0,\infty)\times S^3} \cong \g_i\times [0,\infty)\times S^3 ,
\end{equation}
and in this trivialization $A_i=\dd+a_i$, where $a_i$ is a one-form with values in
$\g_i$ which satisfies
\begin{equation}\label{eq:decay}
     |\nabla^j a_i| \le C_j\, e^{-2s}, \qquad j\ge 0,
\end{equation}
in the cylindrical metric, because $A_i$ is smooth at $p_i$.

The \emph{gluing parameter} is an element of
\[
     \Gl = \Isom^+(\g_1,\g_2),
\]
the space of orientation-preserving isometries $\rho:\g_1\to\g_2$. The groups
$\SO(\g_2)$ and $\SO(\g_1)$ act on $\Gl$ on the left and on the right, and each action
is simply transitive, so $\Gl$ is diffeomorphic to $\SO(3)$. For $\rho\in\Gl$, let
$\g(\rho)\to X_T$ be the $\SO(3)$ bundle obtained from the restrictions of $\g_{E_1}$
and $\g_{E_2}$ to the pieces $\{s_i\le 2T\}$ by identifying them over the neck, using
the trivializations \eqref{eq:radial} and the map $\rho$. So over the neck the bundle
$\g(\rho)$ has two trivializations, with fibres $\g_1$ and $\g_2$, and the two are
related by $\rho$. The bundles $\g(\rho)$ are all isomorphic to $\g_E$, and together
they form a bundle over $X_T\times\Gl$.

Let $\vartheta:\R\to[0,1]$ be a smooth function with $\vartheta(t)=1$ for $t\le-2$ and
$\vartheta(t)=0$ for $t\ge-1$. We define a connection $A'(\rho)$ in $\g(\rho)$ as
follows. On the part of $X_T$ where $t\le 0$, it is equal to $A_1$ on $K_1^\circ$ and
to $\dd+\vartheta(t)\,a_1$ on the neck, in the first trivialization. On the part
where $t\ge 0$, it is defined in the same way using $A_2$, the form $a_2$, the function
$\vartheta(-t)$ and the second trivialization. Thus $A'(\rho)$ is the product
connection, in either trivialization, where $|t|\le1$, and it is anti-self-dual
except where $1\le|t|\le 2$. By \eqref{eq:decay},
\begin{equation}\label{eq:Fplus}
     \bigl|\nabla^j F^+_{A'(\rho)}\bigr| \le C_j\, e^{-2T}, \qquad j\ge0 .
\end{equation}

\begin{proposition}\label{prop:gluing}
There is a $T_0$ such that the following hold for all $T\ge T_0$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item\label{it:glue-a} The moduli space $M^w_3(X,g_T)$ is compact and consists of
regular connections. It has $n=n_1n_2$ connected components, one for each pair
$([A_1],[A_2])$, and each component is diffeomorphic to $\SO(3)$.
\item\label{it:glue-b} For each pair $(A_1,A_2)$ there is a smooth family of
one-forms $a(\rho)$ on $X_T$ with values in $\g(\rho)$, parametrized by $\rho\in\Gl$,
such that the connection $A(\rho)=A'(\rho)+a(\rho)$ is anti-self-dual and the map
\begin{equation}\label{eq:Psi}
     \Psi_T : \Gl\longrightarrow M^w_3(X,g_T), \qquad \rho\longmapsto [A(\rho)],
\end{equation}
is a diffeomorphism onto the component corresponding to the pair. The forms $a(\rho)$
and their first derivatives with respect to $\rho$ are bounded in $L^2_k$ by
$Ce^{-T}$.
\end{enumerate}
\end{proposition}

Part \ref{it:glue-a} is an instance of the gluing theorem for connected sums; see
\cite[Theorem~7.2.62 and Section~7.3]{DK} and \cite[Section~4.4]{DonFloer}. The family
in \ref{it:glue-b} is one way of carrying out the construction. It is described in
Section~\ref{sec:analysis}\ref{ss:dPsi}, where the estimates are proved and where the
meaning of the derivative with respect to $\rho$ is made precise. By \eqref{eq:odd},
\begin{equation}\label{eq:nodd}
     \text{the number $n$ of components of $M^w_3(X,g_T)$ is odd.}
\end{equation}

\subsec{The base-point fibration on the glued family}\label{ss:basepoint}
Let $M_1,\dots,M_n$ be the components of $M^w_3(X,g_T)$. Fix one of them, $M_j$, with
its parametrization $\Psi_T:\Gl\to M_j$. The connections $A(\rho)$ are a family of
irreducible connections in the bundles $\g(\rho)$, so by \eqref{eq:universal} the
pull-back of the universal bundle $\PP$ by $1\times\Psi_T$ is identified with the
family of bundles $\g(\rho)$. This has two consequences.

First, let $X_1^\circ\subset X_T$ be the open set where $t<1$ and let $X_2^\circ$ be
the open set where $t>-1$. By construction, the restriction of $\g(\rho)$ to
$X_i^\circ$ is the restriction of $\g_{E_i}$, independently of $\rho$. So we have
canonical isomorphisms
\begin{equation}\label{eq:product}
     \PP\big|_{X_i^\circ\times M_j} \cong \g_{E_i}\big|_{X_i^\circ}\times M_j ,
     \qquad i=1,2.
\end{equation}

Second, let $p$ be a point of $S_0=\{0\}\times S^3$, and let $\beta$ be the base-point
fibration for this base point. From \eqref{eq:product} and \eqref{eq:radial} we
obtain two trivializations of $\beta$ over $M_j$,
\begin{equation}\label{eq:tau}
     \tau_i : \g_i\times M_j \longrightarrow \beta\big|_{M_j}, \qquad i=1,2,
\end{equation}
and at the point $\Psi_T(\rho)$ of $M_j$ they are related by
\begin{equation}\label{eq:tau12}
     \tau_2(\rho\, v) = \tau_1(v), \qquad v\in \g_1 .
\end{equation}

The tangent bundle of $M_j$ is also related to $\beta$. A tangent vector to $\Gl$ at
$\rho$ is a linear map $\dot\rho:\g_1\to\g_2$ such that $\rho^{-1}\dot\rho$ is a
skew-adjoint endomorphism of $\g_1$, or equivalently such that $\dot\rho\,\rho^{-1}$ is
a skew-adjoint endomorphism of $\g_2$. The adjoint representation identifies $\g_i$
with the Lie algebra $\so(\g_i)$ of skew-adjoint endomorphisms. We write
$\xi_1(\dot\rho)\in\g_1$ and $\xi_2(\dot\rho)\in\g_2$ for the elements corresponding to
$\rho^{-1}\dot\rho$ and $\dot\rho\,\rho^{-1}$. Since $\rho$ is an isomorphism of Lie
algebras, $\xi_2(\dot\rho)=\rho\,\xi_1(\dot\rho)$, and so by \eqref{eq:tau12} the
formula
\begin{equation}\label{eq:Phi}
     \Phi_j\bigl(d\Psi_T(\dot\rho)\bigr) = \tau_1\bigl(\xi_1(\dot\rho)\bigr)
       = \tau_2\bigl(\xi_2(\dot\rho)\bigr)
\end{equation}
defines an isomorphism of vector bundles
\[
     \Phi_j : TM_j \longrightarrow \beta\big|_{M_j}.
\]
In words: to move the gluing parameter is, infinitesimally, to rotate the fibre at $p$
of the glued bundle. We shall write
\begin{equation}\label{eq:phi}
     \phi_i = \Phi_j^{-1}\circ\tau_i , \qquad i=1,2,
\end{equation}
for the two framings of $TM_j$ which correspond to the two trivializations of
$\beta$. In terms of $\Gl$, the framing $\phi_1$ is given by the vector fields
$\rho\mapsto \rho\circ\ad_v$ for $v\in\g_1$, which are invariant under the left action
of $\SO(\g_2)$, and $\phi_2$ is given by the vector fields $\rho\mapsto\ad_v\circ\rho$
for $v\in\g_2$, which are invariant under the right action of $\SO(\g_1)$. If we
identify $\Gl$ with $\SO(3)$ by choosing oriented orthonormal bases for $\g_1$ and
$\g_2$, then $\phi_1$ and $\phi_2$ become the left-invariant and the right-invariant
framings of the group $\SO(3)$.

\pagebreak[3]
\subsec{The parametrized moduli space}\label{ss:W}
The proof of Theorem~\ref{thm:existence} is by contradiction, and begins as follows.

\begin{proposition}\label{prop:W}
Suppose that $g$ is a Riemannian metric on $X$ for which the moduli spaces
$M^w_\kappa(X,g)$ are empty for $\kappa=1,2,3$. Then for all sufficiently large $T$
there is a path of metrics $g_r$, $r\in[0,1]$, from $g_0=g_T$ to $g_1=g$, constant near
its ends, such that the parametrized moduli space
\[
     W = \bigl\{\, (r,[A]) : r\in [0,1],\ [A]\in M^w_3(X,g_r) \,\bigr\}
\]
is a compact, smooth four-manifold with boundary, cut out transversely in the sense of
Proposition~\ref{prop:standard}\ref{it:path}, with
\[
     \partial W = \{0\}\times M^w_3(X,g_T) .
\]
\end{proposition}

\begin{proof}
The hypothesis of Proposition~\ref{prop:standard}\ref{it:path} is satisfied, with
$\kappa=3$, by the metric $g_1=g$, for which the moduli spaces concerned are empty, and
by the metric $g_0=g_T$ when $T$ is large, because of
Propositions~\ref{prop:neck}\ref{it:neckempty}
and~\ref{prop:gluing}\ref{it:glue-a}. So for a generic path the parametrized moduli
space $W$ is a smooth four-manifold with the stated boundary, while the parametrized
moduli spaces for $\kappa'=1$ and $\kappa'=2$ are empty, since their dimensions
would be $-12$ and $-4$. The compactness of $W$ then follows from
Proposition~\ref{prop:standard}\ref{it:compact}.
\end{proof}

In the situation of the proposition, the map $W\to\cB^*$ which sends $(r,[A])$ to
$[A]$ pulls back the universal bundle and the base-point fibration, and we denote the
pull-backs by
\[
     \PP_W \longrightarrow X\times W, \qquad \beta\longrightarrow W .
\]
By \eqref{eq:nodd}, the boundary of $W$ is the union of an odd number of components
$M_1,\dots,M_n$, each of which carries the structure described in
Section~\ref{sec:moduli}\ref{ss:basepoint}: the two trivializations $\tau_1$, $\tau_2$ of
$\beta$, the isomorphism $\Phi_j$, and the two framings $\phi_1$, $\phi_2$. Near its
boundary, $W$ is the product $[0,\epsilon)\times M^w_3(X,g_T)$, so that
\begin{equation}\label{eq:TWboundary}
     TW\big|_{M_j} = \underline{\R}\oplus TM_j ,
\end{equation}
where the first summand is spanned by $\partial/\partial r$. The manifold $W$ is
orientable \cite[Section~5.4]{DK}; see also Corollary~\ref{cor:w2} below. In the next
two sections we shall show that the number of boundary components of such a manifold
$W$ must be even. This contradiction will prove Theorem~\ref{thm:existence}.
\section{The canonical spin structure}\label{sec:spin}

In this section we show that, for any family of connections on $X$, the sum of the
index bundle of the operators $\cD_A$ and the base-point bundle has a canonical spin
structure. For the parametrized moduli space $W$ of Proposition~\ref{prop:W}, it is a
spin structure on $TW\oplus\beta$. We then state the proposition which identifies its
restriction to the boundary of $W$, and we explain how that proposition will be
proved.

\subsec{Framings and spin structures}\label{ss:spin}
We begin with some conventions. Let $V$ be an oriented real vector bundle of rank $m$
over a finite complex $B$. Spin structures on $V$ are to be understood stably: a spin
structure on $V$ is the same thing as a spin structure on $V\oplus\underline{\R}^k$ for
any $k$. They exist if and only if $w_2(V)=0$, and then they form a principal
homogeneous space for $H^1(B;\F)$. So if $B$ is simply connected and $w_2(V)=0$, then
$V$ has exactly one spin structure.

By a \emph{framing} of $V$ we mean a trivialization
$\phi:\underline{\R}^m\to V$. A framing determines a spin structure $\fs(\phi)$. We do
not require framings to preserve orientation: if $\phi$ reverses the orientation, then
$\fs(\phi)$ is defined by first composing $\phi$ with a reflection of $\R^m$, the result
being independent of the reflection. With this convention, a constant change of basis
does not affect the spin structure: if $B$ is connected, then
$\fs(\phi\circ c)=\fs(\phi)$ for every $c\in\Orth(m)$. More generally, for a map
$u:B\to\SO(m)$ with $m\ge3$, we have $\fs(\phi\circ u)=\fs(\phi)$ if and only if $u$
lifts to $\Spin(m)$. In the same way, the spin structures of $V$ correspond canonically
to those of the same bundle with the opposite orientation. So for a bundle which is
orientable, but for which no orientation has been chosen, we shall speak of its spin
structures all the same.

\begin{lemma}\label{lem:double}
Let $V$ be an oriented real vector bundle of rank $m$. Then the bundle $V\oplus V$ has
a canonical
spin structure, and if $\tau$ is an oriented framing of $V$ over a subset of the base,
then the canonical spin structure is equal to $\fs(\tau\oplus\tau)$ there.
\end{lemma}

\begin{proof}
The structure group of $V\oplus V$ is $\SO(m)$, embedded diagonally in $\SO(2m)$. The
diagonal embedding induces multiplication by two on the fundamental group, which is
the zero map to $\pi_1(\SO(2m))$, so it lifts uniquely to a homomorphism
$\SO(m)\to\Spin(2m)$.
\end{proof}

\subsec{The index bundle}\label{ss:quat}
In this subsection only, $X$ may be any closed, connected, spin Riemannian
four-manifold. Let $B$ be a finite complex, and let $\PP_B\to X\times B$ be an
$\SO(3)$ bundle. Suppose we are given a continuous family of metrics $g_b$ on $X$,
and of connections $A_b$ in the restrictions of $\PP_B$ to the slices
$X\times\{b\}$. We refer to this as a \emph{family of connections} parametrized by
$B$. The operators $\cD_{A_b}$ of \eqref{eq:DA}, formed with the metrics
$g_b$, are a family of elliptic operators, and so have an index $\ind(\cD)\in\KO(B)$
\cite{AS4}. Let $p$ be a point of $X$, and let $\beta_B$ be the restriction of
$\PP_B$ to $\{p\}\times B$.

\begin{proposition}\label{prop:index}
In the situation just described,
\[
     \ind(\cD) - n_X\,[\beta_B] \;\in\; \image\bigl(\KSp(B)\to\KO(B)\bigr),
\]
where $n_X = -\frac14\bigl(2\chi(X)+3\sigma(X)\bigr)$. In particular, $n_X=0$ if
$X$ is a K3 surface, and $n_X=1$ if $X$ is the connected sum of two K3 surfaces.
\end{proposition}

\begin{proof}
The space of metrics is contractible, so we may suppose that the metrics $g_b$ are all
equal. Let $S^+$ and $S^-$ be the spin bundles of $X$. These are quaternionic line
bundles, and we take the quaternions to act on the right, so that the action commutes
with Clifford multiplication. Clifford multiplication gives isomorphisms of real vector
bundles
\[
      \Lambda^1\cong\Hom_\HH(S^+,S^-), \qquad
      \Lambda^0\oplus\Lambda^+\cong\End_\HH(S^+),
\]
and under these isomorphisms the symbol of $d^*\oplus d^+$ at a cotangent vector
$\xi$ becomes the map $\varphi\mapsto c(\xi)\circ\varphi$, where
$c(\xi):S^-\to S^+$ is Clifford multiplication. This is the familiar identification
of $d^*\oplus d^+$ with a Dirac operator \cite{AHS}. So the family $\cD_A$ has the same
symbol, and therefore the same index, as a family of operators
\begin{equation}\label{eq:dirac1}
      \Gamma\bigl(\Hom_\HH(S^+,S^-)\otimes \PP_b\bigr) \longrightarrow
      \Gamma\bigl(\Hom_\HH(S^+,S^+)\otimes \PP_b\bigr),
\end{equation}
namely the Dirac operators from $S^-$ to $S^+$ coupled to $\PP_b$ by the connections
$A_b$, acting by composition on the homomorphisms from $S^+$.

We compare \eqref{eq:dirac1} with the family of coupled Dirac operators themselves,
\begin{equation}\label{eq:dirac2}
      \Dirac_{A_b} : \Gamma\bigl(S^-\otimes_\R \PP_b\bigr) \longrightarrow
      \Gamma\bigl(S^+\otimes_\R \PP_b\bigr).
\end{equation}
These operators commute with the action of $\HH$, so their kernels and cokernels are
quaternionic vector spaces, and the index of the family \eqref{eq:dirac2} lies in the
image of $\KSp(B)$. Now \eqref{eq:dirac2} is what one obtains from \eqref{eq:dirac1} on
replacing the quaternionic line bundle $S^+$, in its role as the source of the
homomorphisms, by the trivial bundle $\underline{\HH}$. A quaternionic line bundle is
trivial on any complex of dimension three, so $S^+$ is trivial on the complement of the
point $p$. A choice of trivialization gives an isomorphism between the symbols of the
families \eqref{eq:dirac1} and \eqref{eq:dirac2} outside a ball $U$ centred at $p$.
Over $U\times B$, the bundle $\PP_B$ is isomorphic to the pull-back of $\beta_B$, so
that both families there are obtained from a single operator on $U$ by tensoring
with $\beta_B$. By the excision property of the index of a family, and its
multiplicative property \cite{AS4, AS5} (see also \cite[Section~7.1]{DK}), the
difference of the two indices is therefore $n\,[\beta_B]$, where $n$ is an integer
which depends only on $X$. The same applies when the coefficient bundle is any
real vector bundle, so to evaluate $n$ we can take $B$ to be a point and replace
$\PP_B$ by the trivial real line bundle. The index of $d^*\oplus d^+$ is
$-(1-b_1+b^+)=-\frac12(\chi+\sigma)$, and the index of the real operator underlying the
Dirac operator from $S^-$ to $S^+$ is $\sigma/4$. So
\[
       n = -\tfrac12(\chi+\sigma) - \tfrac14\sigma = n_X .
\]
For a K3 surface, $\chi=24$ and $\sigma=-16$. For the connected sum of two,
$\chi=46$ and $\sigma=-32$.
\end{proof}

\begin{remark}
The integer $n_X$ is the second Chern number of $S^+$, the obstruction to
trivializing it. For a K3 surface it is zero, and Proposition~\ref{prop:index} is then
\cite[Proposition~4.3]{KMK3}, where it is proved by taking a hyperk\"ahler metric, for
which $S^+$ is flat.
\end{remark}

\subsec{The canonical spin structure}\label{ss:canonical}
We return to the manifold $X=K_1\mathbin{\#} K_2$ and the bundle $E$ of
Section~\ref{sec:moduli}\ref{ss:bundles}, and we take the base point $p$ on the sphere
$S_0$, as in Section~\ref{sec:moduli}\ref{ss:basepoint}. From now on, a \emph{family of
connections} parametrized by a finite complex $B$ is a family as in
Section~\ref{sec:spin}\ref{ss:quat} in which the restriction $\PP_b$ of $\PP_B$ to
each slice $X\times\{b\}$ is isomorphic to $\g_E$. The connections are not required to
be irreducible. Families can be pulled back by maps $B'\to B$, and in particular they
can be restricted to subcomplexes. By \eqref{eq:universal}, a family of irreducible
connections is the same thing as a map from $B$ to $\cB^*$ together with a family of
metrics. The example to keep in mind is the parametrized moduli space $W$ of
Proposition~\ref{prop:W}, with the bundle $\PP_W$, the metrics $g_r$ and the
tautological connections.

Fix an integer $k\ge 3$. For a family of connections, the operators $\cD_{A_b}$ act
from the Sobolev space $L^2_k(X;\Lambda^1\otimes\PP_b)$ to
$L^2_{k-1}(X;(\Lambda^0\oplus\Lambda^+)\otimes\PP_b)$, and their index is $3$, by
\eqref{eq:dim}. A \emph{stabilization} of the family is a continuous family of
surjective operators
\begin{equation}\label{eq:stab}
     P_b : L^2_k\bigl(X;\Lambda^1\otimes\PP_b\bigr)\oplus J_1 \longrightarrow
           L^2_{k-1}\bigl(X;(\Lambda^0\oplus\Lambda^+)\otimes\PP_b\bigr)\oplus J_2 ,
     \qquad b\in B,
\end{equation}
where $J_1$ and $J_2$ are finite-dimensional real vector spaces, such that $P_b$
differs from $\cD_{A_b}\oplus 0$ by an operator of finite rank. The kernels of the
operators $P_b$ form a vector bundle $\cK(P)\to B$ of rank $3+\dim J_1-\dim J_2$, and
\begin{equation}\label{eq:Kclass}
     [\cK(P)] = \ind(\cD) + \dim J_1 - \dim J_2
\end{equation}
in $\KO(B)$; this is how the index of a family is defined \cite{AS4}. Stabilizations
exist, and any two of them can be joined by a path of stabilizations after trivial
summands have been added, because the operators which differ from $\cD_{A_b}\oplus0$
by operators of finite rank form an affine space. In this way the kernel bundles of
any two stabilizations $P$ and $P'$ are identified, stably, by an isomorphism which is
unique up to homotopy. So a spin structure on $\cK(P)\oplus\beta_B$ determines one on
$\cK(P')\oplus\beta_B$, and we can speak of a \emph{spin structure on
$\ind(\cD)\oplus\beta_B$} without reference to a particular stabilization.

The next lemma is a theorem of Akbulut, Mrowka and Ruan \cite{AMR}. We state it in
the generality of Section~\ref{sec:moduli}\ref{ss:conv}.

\begin{lemma}[{\cite[Theorem~1]{AMR}}]\label{lem:connected}
Let $Z$ be a closed, oriented, simply connected four-manifold, and let $E\to Z$ be a
$\U(2)$ bundle with $c_1(E)=w$. Suppose that $\bar w\ne w_2(Z)$; for example, that $Z$
is spin and $\bar w\ne 0$. Then the space $\cB^*$ of irreducible connections modulo
gauge is simply connected. Consequently:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item\label{it:conn-a} the group $\cG/\{\pm1\}$ of automorphisms of the $\SO(3)$
bundle $\g_E$ is connected;
\item\label{it:conn-b} if $\g\to Z\times S^1$ is an $\SO(3)$ bundle whose restriction
to each slice $Z\times\{\theta\}$ is isomorphic to $\g_E$, then $\g$ extends to an
$\SO(3)$ bundle over $Z\times D^2$.
\end{enumerate}
\end{lemma}

\begin{proof}
The theorem cited concerns an $\SO(3)$ bundle $P$ over $Z$, and the space of
irreducible connections in $P$ modulo the group of all automorphisms of $P$. It
states that the fundamental group of this space has order two if $w_2(P)=w_2(Z)$ and
$p_1(P)[Z]\equiv\sigma(Z)$ mod $8$, and is trivial otherwise. When $P$ is $\g_E$, the
space in question is $\cB^*$, because $\cG/\{\pm1\}$ is the group of all automorphisms
of $\g_E$, as we noted in Section~\ref{sec:moduli}\ref{ss:conv}; and $w_2(\g_E)=\bar
w$ is different from $w_2(Z)$. So $\cB^*$ is simply connected.

For \ref{it:conn-a}, recall that the space $\cA^*$ of irreducible connections is
weakly contractible, because the reducible connections have infinite codimension in
the affine space $\cA$, and that $\cG/\{\pm1\}$ acts freely on $\cA^*$ with quotient
$\cB^*$ \cite[Section~5.1]{DK}. So the group of components of $\cG/\{\pm1\}$ is the
fundamental group of $\cB^*$. For \ref{it:conn-b}, the bundle $\g$ is obtained from
$\g_E\times[0,1]$ by identifying the two ends using an automorphism of $\g_E$. By
\ref{it:conn-a}, the automorphism is homotopic to the identity. So the bundle $\g$ is
isomorphic to $\g_E\times S^1$, and it extends.
\end{proof}

By the same theorem, the hypothesis $\bar w\ne w_2(Z)$ cannot be omitted: the
fundamental group of $\cB^*$ has order two when $\bar w=w_2(Z)$ and
$p_1(\g_E)[Z]\equiv\sigma(Z)$ mod $8$. When $Z$ is spin and $w=0$, the second condition
says that the instanton number is even, and $H^1(\cB^*;\F)$ is then the home of the
class $u_1$ of \cite{Don86}, which we shall meet in Section~\ref{sec:donaldson}.

\begin{proposition}\label{prop:canonical}
For every family of connections on $X$ parametrized by a finite complex $B$, there is
a spin structure on $\ind(\cD)\oplus\beta_B$. There is a unique way to choose one for
each such family so that the choices are compatible with pull-backs.
\end{proposition}

\begin{proof}
By Proposition~\ref{prop:index}, with $n_X=1$, the class $\ind(\cD)-[\beta_B]$ lies in
the image of $\KSp(B)$. A class in the image of $\KSp(B)$ has vanishing first and
second Stiefel--Whitney classes, because the symplectic groups are $2$-connected. So
$\ind(\cD)$ and $[\beta_B]$ have the same $w_1$ and the same $w_2$, and since $\beta_B$
is orientable it follows that, for any stabilization $P$, the bundle
$\cK(P)\oplus\beta_B$ is orientable and has $w_2=0$. So $\ind(\cD)\oplus\beta_B$ has a
spin structure, and it has only one if the components of $B$ are simply connected. In
that case there is nothing to choose.

In general, let $B'$ be a finite complex obtained from $B$ by attaching two-cells in
such a way that the components of $B'$ are simply connected. The family extends to a
family parametrized by $B'$: the bundle $\PP_B$ extends over $X\times B'$ by
Lemma~\ref{lem:connected}\ref{it:conn-b}, applied to its pull-back by the attaching map
of each two-cell, and the connections and the metrics extend because the spaces of
connections and of metrics are contractible. Compatibility with restriction requires
the spin structure for $B$ to be the restriction of the unique spin structure for
$B'$. This proves the uniqueness, and for the existence we must show that the result
is independent of the choices and compatible with pull-backs. So let $f:B_1\to B_2$ be
a map, let the family over $B_1$ be the pull-back of a family over $B_2$, and let
$B_1'$ and $B_2'$ be extensions as above. The union of $B_1'$, the mapping cylinder of
$f$ and $B_2'$ carries a family of connections which restricts to the given families
on $B_1'$ and $B_2'$. Attaching two-cells and extending once more, we obtain a family
whose parameter space has simply connected components and contains $B_1'$ and
$B_2'$. Its unique spin structure restricts to the unique spin structures over $B_1'$
and $B_2'$. So the spin structure over $B_1$ which is obtained from $B_1'$ is the
pull-back by $f$ of the spin structure over $B_2$ which is obtained from $B_2'$. When
$f$ is the identity, this is the independence of the choices.
\end{proof}

We call the spin structure of Proposition~\ref{prop:canonical} the \emph{canonical
spin structure} of the family. If the connections in the family are irreducible, it is
the pull-back of the unique spin structure of $\ind(\cD)\oplus\beta$ over the simply
connected space $\cB^*$. The proof of the proposition shows how it can be recognized:
it is the spin structure which extends over every larger family.

\subsec{The restriction to the boundary}\label{ss:canon}
Let $W$ be the parametrized moduli space of Proposition~\ref{prop:W}, with its family
of connections.

\begin{corollary}\label{cor:w2}
The operators \eqref{eq:param-op} are a stabilization of the family of connections
parametrized by $W$, and the kernel bundle is $TW$. Consequently $[TW] = \ind(\cD)+1$
in $\KO(W)$, the manifold $W$ is orientable, $w_2(TW)=w_2(\beta)$, and the bundle
$TW\oplus\beta$ has a canonical spin structure.
\end{corollary}

\begin{proof}
The operators \eqref{eq:param-op} are surjective, with kernel $TW$, and they differ
from the operators $\cD_A\oplus 0$ on $\Omega^1(X;\PP_b)\oplus\R$ by operators of
rank one. So they are a stabilization, with $J_1=\R$ and $J_2=0$. The remaining
assertions follow from \eqref{eq:Kclass}, from Proposition~\ref{prop:canonical}, and
from the first paragraph of its proof.
\end{proof}

We write $\fs_W$ for the canonical spin structure on $TW\oplus\beta$. We fix an
orientation of $W$, and we orient each $M_j$ as a boundary component of $W$. By
\eqref{eq:TWboundary}, we have $(TW\oplus\beta)|_{M_j}
=\underline{\R}\oplus TM_j\oplus\beta$, and the isomorphism $\Phi_j$ of
\eqref{eq:Phi} identifies this bundle with
$\underline{\R}\oplus\beta\oplus\beta$. We define $\fs_j$ to be the spin structure on
$(TW\oplus\beta)|_{M_j}$ which corresponds to the canonical spin structure of the
double $\beta\oplus\beta$. In terms of the framings \eqref{eq:tau} and
\eqref{eq:phi}, and the outward normal $\nu$, Lemma~\ref{lem:double} says that
\begin{equation}\label{eq:sj}
     \fs_j = \fs(\nu\oplus\phi_1\oplus\tau_1) = \fs(\nu\oplus\phi_2\oplus\tau_2),
\end{equation}
because $\nu\oplus\phi_i\oplus\tau_i$ corresponds to the framing
$1\oplus\tau_i\oplus\tau_i$ under the isomorphism.

\begin{proposition}\label{prop:spin}
For every $j$, the restriction of the canonical spin structure $\fs_W$ to $M_j$ is
$\fs_j$.
\end{proposition}

Since $M_j$ is a copy of $\RP^3$, the restriction of $TW\oplus\beta$ to $M_j$ has two
spin structures: the structure $\fs_j$, and the other one, which is
$\fs(\nu\oplus\phi_1\oplus\tau_2)$. It will be apparent in
Section~\ref{sec:obstruction} that, if the restriction of $\fs_W$ were the other one,
the argument would give no contradiction; see Remark~\ref{rem:orientation}.

The proposition can be expressed in terms of the three-manifold $M_j$ alone. A
trivialization of $\beta$ over $M_j$ turns a spin structure on
$(TW\oplus\beta)|_{M_j}$ into a spin structure on $M_j$. By \eqref{eq:tau12}, the
trivializations $\tau_1$ and $\tau_2$ differ by the map $M_j\to\SO(3)$ which
corresponds to the identity map of the gluing parameter space, and this map does not
lift to $\Spin(3)$. So $\tau_1$ and $\tau_2$ turn $\fs_W$ into the two different spin
structures of $M_j$. For the same reason, $\fs(\phi_1)$ and $\fs(\phi_2)$ are the two
different spin structures of $M_j$. By \eqref{eq:sj}, Proposition~\ref{prop:spin} is
the statement that $\fs_W$ and $\tau_i$ together determine the spin structure
$\fs(\phi_i)$ on $M_j$, for $i=1$ and for $i=2$, and not the other way round.

\subsec{The role of the discs}\label{ss:discs}
The proof of Proposition~\ref{prop:spin} occupies Sections~\ref{sec:disc}
and~\ref{sec:analysis}. We explain now how it will go.

A spin structure on a bundle over $M_j$ is determined by its restriction to a loop
$\gamma_j\subset M_j$ which generates the fundamental group of $M_j$, a group of order
two. So what has to be decided is which of the two spin structures on the restriction
of $TW\oplus\beta$ to the circle $\gamma_j$ is the canonical one. By
Lemma~\ref{lem:connected}, the family of connections over $\gamma_j$ extends to a
family parametrized by a disc $D_j$ with boundary $\gamma_j$. The canonical spin
structure of the family over $D_j$ restricts to the canonical spin structure over
$\gamma_j$; and over a disc a bundle has only one spin structure, the one defined by
any framing. So if, over $D_j$, we have a framing of the base-point bundle and a
framing of the kernel bundle of a stabilization, then the canonical spin structure on
$\gamma_j$ is the one which these framings define there. It remains to compare the
framings, along $\gamma_j$, with $\tau_1$ and with $\nu\oplus\phi_1$. If they agree
up to homotopy, then the restriction of $\fs_W$ to $M_j$ is $\fs_j$. If they were to
differ by a loop which generates the fundamental group of the orthogonal group, it
would be the other spin structure. The following lemma records the conclusion.

\begin{lemma}\label{lem:extension}
Let $\gamma_j\subset M_j$ be an embedded loop which generates the fundamental group of
$M_j$. Suppose that the following exist.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item\label{it:ext-a} An extension of the family of connections over $\gamma_j$, the
restriction of the family over $W$, to a family of connections parametrized by a disc
$D_j$ with boundary $\gamma_j$.
\item\label{it:ext-b} A stabilization of the family over $D_j$ whose restriction to
$\gamma_j$ is the direct sum of the operators \eqref{eq:param-op} and the identity map
of a finite-dimensional vector space. Its kernel bundle $\cK\to D_j$ then has rank
four, and $\cK|_{\gamma_j}=TW|_{\gamma_j}$.
\item\label{it:ext-c} A framing of $\cK$ over $D_j$ whose restriction to $\gamma_j$ is
homotopic to the restriction of $\nu\oplus\phi_1$, and a framing of the base-point
bundle of the family over $D_j$ whose restriction to $\gamma_j$ is homotopic to the
restriction of $\tau_1$, in each case up to a constant change of basis.
\end{enumerate}
Then the restriction of $\fs_W$ to $M_j$ is $\fs_j$.
\end{lemma}

\begin{proof}
The canonical spin structure is compatible with restriction. So the restriction of
$\fs_W$ to $\gamma_j$ is the canonical spin structure of the family over
$\gamma_j$, and this is also the restriction of the canonical spin structure of the
family over $D_j$. In terms of the stabilization in \ref{it:ext-b}, the latter is a
spin structure on the sum of $\cK$ and the base-point bundle. A bundle over a disc has
only one spin structure, so it is the spin structure defined by the two framings in
\ref{it:ext-c}. Restricting to $\gamma_j$ and comparing with \eqref{eq:sj}, we see
that $\fs_W$ and $\fs_j$ have the same restriction to $\gamma_j$. But the restriction
map $H^1(M_j;\F)\to H^1(\gamma_j;\F)$ is injective, so two spin structures on a bundle
over $M_j$ which agree on $\gamma_j$ are equal.
\end{proof}

The lemma does not say how the disc and the framings are to be found.
Lemma~\ref{lem:connected} provides a disc, but not one with which we can compute, and
it is in order to have an explicit disc that the bundles $E_i$ were chosen as they
were in Section~\ref{sec:moduli}\ref{ss:bundles}. The loop $\gamma_j$ will be obtained
by rotating the gluing parameter about an axis in $\g_2$. This has the same effect as
keeping the gluing parameter fixed and applying to the instanton $A_2$ those gauge
transformations of $\g_{E_2}=\underline{\R}\oplus\cL_2$ which rotate the summand
$\cL_2$. These multiply the component of $A_2$ in $\cL_2$ by $e^{i\theta}$. The disc
consists of the connections obtained by multiplying the same component by $z$, for
$|z|\le1$, glued to the instanton $A_1$. Nothing changes on the first summand of $X$,
so the base-point bundle is framed over the disc by the fibre of $\g_{E_1}$,
compatibly with $\tau_1$. On the second summand, the circle acts on the family of
operators over the disc, and this allows the index of the family to be computed
(Section~\ref{sec:disc}). When the neck is long, the kernels of the stabilized
operators on $X$ are spanned, up to small errors, by one-forms which on the neck have
the form $v\,\dd t$ with $v$ constant, and these give a framing of the kernel bundle
over the disc. Finally, a calculation of the derivative of the gluing map $\Psi_T$
shows that along $\gamma_j$ this framing agrees with $\phi_1$, up to a constant change
of basis (Section~\ref{sec:analysis}).
\section{The obstruction}\label{sec:obstruction}

In this section we prove Theorem~\ref{thm:existence}, assuming
Proposition~\ref{prop:spin}. Throughout the section, $W$ is a parametrized moduli
space as in Proposition~\ref{prop:W}. It has its orientation, its boundary components
$M_1,\dots,M_n$, the bundle $\beta\to W$, and the canonical spin structure $\fs_W$ on
$TW\oplus\beta$. We shall obtain two formulae for the signature of $W$ modulo $8$, one
from each of the trivializations $\tau_1$ and $\tau_2$ of $\beta$ over the boundary,
and we shall see that they are inconsistent when $n$ is odd.

\subsec{Relative Pontryagin numbers and the Hirzebruch defect}\label{ss:defect}
Let $V$ be a real vector bundle over a compact oriented four-manifold $W$ with
boundary, and let $\tau$ be a framing of $V$ over $\partial W$. We write
$p_1(V;\tau)\in\Z$ for the relative Pontryagin number: the evaluation on the
fundamental class of the first Pontryagin class of the bundle over $W/\partial W$
which is obtained from $V$ by means of $\tau$. If $\tau'=\tau\circ u$ is another
framing, for some map $u:\partial W\to\Orth(m)$, then
\begin{equation}\label{eq:changeframing}
     p_1(V;\tau) - p_1(V;\tau') = c(\partial W,u),
\end{equation}
where the right-hand side depends only on the oriented manifold $\partial W$ and the
map $u$: it is the relative Pontryagin number of the trivial bundle over a collar
$[0,1]\times\partial W$, framed by the identity at one end and by $u$ at the other.
The number $c(\partial W,u)$ is additive over the components of $\partial W$, and it
is unchanged if $u$ is replaced by $1\oplus u:\partial W\to \Orth(m+1)$.

Now let $M$ be a closed oriented three-manifold with a framing $\phi$ of its tangent
bundle. If $C$ is a compact oriented four-manifold with boundary $M$, then
$TC|_M=\underline{\R}\oplus TM$, where the first summand is spanned by the outward
normal $\nu$. So $\nu\oplus\phi$ is a framing of $TC$ over the boundary. The
\emph{Hirzebruch defect} of $\phi$ is the integer
\begin{equation}\label{eq:defect}
     h(M,\phi) = p_1(TC;\nu\oplus\phi) - 3\,\sigma(C),
\end{equation}
which is independent of $C$, by the additivity of the signature and the signature
theorem; see \cite{Atiyah} and \cite[Section~1]{KirbyMelvin}. It changes sign if the
orientation of $M$ is reversed. By the same token, if $W$ is a compact oriented
four-manifold whose boundary components $M_j$ have framings $\phi^j$, then
\begin{equation}\label{eq:defectsum}
     p_1(TW;\nu\oplus\phi) = 3\,\sigma(W) + \sum_j h(M_j,\phi^j) .
\end{equation}
The spin structure $\fs(\phi)$ on $M$ is a \emph{spin boundary} of a compact spin
manifold $C$ if $\partial C=M$ and the spin structure of $C$ restricts to
$\fs(\nu\oplus\phi)$ on $TC|_M$.

The following lemma records what we need to know about the group $\SO(3)$. It is
contained in \cite[Example~2.9]{KirbyMelvin}, where it is shown that the two Lie
framings of $\SO(3)$ have Hirzebruch defect $\pm1$ and induce the spin structures with
Rokhlin invariant $\pm1$.

\begin{lemma}\label{lem:lie}
Let $M$ be the group $\SO(3)$, with either orientation, and let $\phi_L$ and $\phi_R$
be its left-invariant and right-invariant framings.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item\label{it:lie-a} We have $h(M,\phi_L) = -h(M,\phi_R) = \pm 1$.
\item\label{it:lie-b} For $\phi=\phi_L$ and for $\phi=\phi_R$, the spin structure
$\fs(\phi)$ is a spin boundary of a compact spin four-manifold $C_\phi$ with
$\sigma(C_\phi) = h(M,\phi)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $S^3\subset\HH$ be the group of unit quaternions, oriented as the boundary of the
unit ball, and identify $\SO(3)$ with $S^3/\{\pm1\}$. It is enough to treat the
orientation of $M$ which is induced from $S^3$, because reversing the orientation
changes the sign of $h$ and replaces $C_\phi$ by $-C_\phi$. The left-invariant and
right-invariant vector fields on $S^3$ are $q\mapsto qv$ and $q\mapsto vq$, for
imaginary quaternions $v$, and they descend to the invariant vector fields on $M$.

Consider $\phi_R$ first. Regard $\HH$ as $\C^2$, using left multiplication by $i$ as the
complex structure, and let $C$ be the minimal resolution of the unit ball in
$\C^2/\{\pm1\}$. This is a disc bundle over a rational curve of self-intersection
$-2$. It is simply connected, with $\chi(C)=2$ and $\sigma(C)=-1$, its oriented
boundary is $M$, and near the boundary it is a quotient of a domain in $\C^2$. The form
$dz_1\wedge dz_2$ is invariant under $\pm1$ and extends to a nowhere-vanishing
holomorphic two-form on $C$: in the coordinates $\zeta_1=z_1^2$ and
$\zeta_2=z_2/z_1$ on the resolution it is $\frac12\, d\zeta_1\wedge d\zeta_2$. So the
structure group of $TC$ reduces to
$\SU(2)$, for a hermitian metric which is flat near the boundary. On $\partial C$,
the frame $(q,iq,jq,kq)$, which consists of the outward normal followed by $\phi_R$,
is the complex frame $(q,jq)$, and it is special unitary because right multiplication
by $q$ belongs to $\SU(2)$. Two things follow. First, the spin structure of the simply
connected manifold $C$ is the one determined by the $\SU(2)$ structure, so its
restriction to the boundary is $\fs(\nu\oplus\phi_R)$. Second, relative to this frame
the first Chern class of $TC$ is zero, and the second Chern number is the Euler number
of $TC$ relative to the outward normal, which is $\chi(C)=2$. So
$p_1(TC;\nu\oplus\phi_R)=-2c_2=-4$, and
\[
     h(M,\phi_R) = -4 - 3\,\sigma(C) = -1 = \sigma(C) .
\]

For $\phi_L$, we observe that the inversion map of the group $\SO(3)$ reverses
orientation and carries left-invariant vector fields to right-invariant vector fields.
So $(M,\phi_L)$ is isomorphic to $(-M,\phi_R)$, up to a constant change of basis in the
framing, and the assertions for $\phi_L$ follow from those for $\phi_R$, with
$-C$ in place of $C$.
\end{proof}

\subsec{A congruence modulo eight}\label{ss:mod8}
The next lemma is a statement about closed manifolds.

\begin{lemma}\label{lem:mod8}
Let $Y$ be a closed, oriented, smooth four-manifold, let $\Sigma$ be a two-sphere with
base point $*$, and let $\VV\to\Sigma\times Y$ be an $\SO(3)$ bundle. Write $\beta_Y$
for the restriction of $\VV$ to $\{*\}\times Y$. Suppose that
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item\label{it:mod8-a} $w_2(\beta_Y)=w_2(Y)$, and
\item\label{it:mod8-b} the restriction of $\VV$ to $\Sigma\times\{y\}$ has non-zero
second Stiefel--Whitney class, for every $y\in Y$.
\end{enumerate}
Then
\[
      p_1(\beta_Y)[Y] \equiv \sigma(Y) \pmod 8 .
\]
\end{lemma}

\begin{proof}
Let $u$ be the generator of $H^2(\Sigma;\Z)$, and let $c\in H^2(Y;\Z)$ be an integral
lift of $w_2(Y)$, which exists by \cite{HirzebruchHopf}; see also
\cite{TeichnerVogt}. We use the same notation for the pull-backs of these classes to
$\Sigma\times Y$. Because $H^1(\Sigma;\F)=0$, the K\"unneth formula and the two
hypotheses give
\[
      w_2(\VV) = \bar u + \bar c .
\]
So there is a $\U(2)$ bundle $\mathbb{E}\to\Sigma\times Y$ with
$\g_{\mathbb{E}}\cong\VV$ and $c_1(\mathbb{E})=u+c$. By the K\"unneth formula
again, we can write
\[
      c_2(\mathbb{E}) = y + u\, d , \qquad y\in H^4(Y;\Z), \quad d\in H^2(Y;\Z).
\]
We claim that $y[Y]$ is even. For a $\U(2)$ bundle one has $\Sq^2\bar c_2=\bar c_1\bar
c_2$, as a case of Wu's formula for the Stiefel--Whitney classes of the underlying real
bundle. On the other hand, on the closed six-manifold $\Sigma\times Y$ the operation
$\Sq^2$ from degree four to degree six is the cup product with the Wu class, which is
$w_2(\Sigma\times Y)=\bar c$. So
\[
      (\bar u+\bar c)\,\bar c_2(\mathbb{E}) = \bar c\;\bar c_2(\mathbb{E}),
\]
which is to say $\bar u\,\bar c_2(\mathbb{E})=0$, and since $u^2=0$ this is the
claim. Restricting to $\{*\}\times Y$, where $\mathbb{E}$ has Chern classes $c$ and
$y$, we obtain
\[
      p_1(\beta_Y)[Y] = (c^2-4y)[Y] \equiv c^2[Y] \equiv \sigma(Y) \pmod 8 .
\]
For the last step, $c$ is a characteristic element for the unimodular form on
$H^2(Y;\Z)$ modulo torsion, and the square of a characteristic element is congruent to
the signature mod $8$ \cite{vanderBlij}.
\end{proof}

\subsec{Two formulae for the signature}\label{ss:signature}
We return to $W$. Recall from Section~\ref{sec:moduli}\ref{ss:basepoint} that each
$M_j$ is identified with $\SO(3)$ in such a way that $\phi_1$ and $\phi_2$ are the
left-invariant and right-invariant framings.

\begin{proposition}\label{prop:signature}
For $i=1$ and for $i=2$, we have
\begin{equation}\label{eq:signature}
     \sigma(W) \equiv p_1(\beta;\tau_i) + \sum_{j=1}^n h(M_j,\phi_i) \pmod 8 .
\end{equation}
\end{proposition}

\begin{proof}
Fix $i$. We close up $W$ and apply Lemma~\ref{lem:mod8}. By
Lemma~\ref{lem:lie}\ref{it:lie-b}, for each $j$ there is a compact spin four-manifold
$C_j$ such that $(M_j,\fs(\phi_i))$ is a spin boundary of $C_j$ and $\sigma(C_j) =
h(M_j,\phi_i)$. Let
\[
     Y = W \cup \bigcup_j \bigl(-C_j\bigr)
\]
be the closed oriented four-manifold obtained by attaching these to $W$, and let
$\beta_Y\to Y$ be the oriented three-plane bundle obtained from $\beta\to W$ and the
trivial bundles $\g_i\times C_j$ by means of the trivializations $\tau_i$ of
$\beta$ over the $M_j$. Then $p_1(\beta_Y)[Y]=p_1(\beta;\tau_i)$, by the definition
of the relative Pontryagin number, and by the additivity of the signature
\[
     \sigma(Y) = \sigma(W) - \sum_j\sigma(C_j) = \sigma(W)-\sum_j h(M_j,\phi_i) .
\]
So \eqref{eq:signature} is the assertion that $p_1(\beta_Y)[Y]\equiv\sigma(Y)$ modulo
$8$, and it is enough to verify the two hypotheses of Lemma~\ref{lem:mod8} for a
suitable bundle $\VV$ over $\Sigma\times Y$.

We begin with the bundle $\VV$. The open set $X_i^\circ\subset X_T$ of
Section~\ref{sec:moduli}\ref{ss:basepoint} is simply connected and contains $p$, and
the restriction of $\bar w$ to it is non-zero, because $\bar w_i\ne0$. So by the
Hurewicz theorem there is a map $f_i:\Sigma\to X_i^\circ$, with $f_i(*)=p$, such that
$f_i^*(w)$ is an odd multiple of the generator of $H^2(\Sigma;\Z)$. Let $\VV_W$ be the
pull-back of the universal bundle $\PP_W$ by the map $f_i\times 1:\Sigma\times W\to
X\times W$. By \eqref{eq:product}, the restriction of $\VV_W$ to $\Sigma\times M_j$ is
identified with $f_i^*(\g_{E_i})\times M_j$. So we can extend $\VV_W$ to a bundle
$\VV\to\Sigma\times Y$, using the bundle $f_i^*(\g_{E_i})\times C_j$ over
$\Sigma\times C_j$. At the base point of $\Sigma$, the identification
\eqref{eq:product} is the trivialization $\tau_i$, by the definition of the latter, so
the restriction of $\VV$ to $\{*\}\times Y$ is $\beta_Y$. The restriction of $\VV$ to
$\Sigma\times\{y\}$ is isomorphic to $f_i^*(\g_E)$ for every $y$, and its second
Stiefel--Whitney class is $f_i^*(\bar w)\ne0$. This is hypothesis \ref{it:mod8-b}.

For hypothesis \ref{it:mod8-a} we use the canonical spin structure. By
Proposition~\ref{prop:spin} and \eqref{eq:sj}, the restriction of $\fs_W$ to $M_j$ is
$\fs(\nu\oplus\phi_i\oplus\tau_i)$. On the other hand, the bundle
$TC_j\oplus\underline{\g_i}$ has a spin structure, coming from the spin structure of
$C_j$ and the trivialization of the second summand, and its restriction to the
boundary is again $\fs(\nu\oplus\phi_i\oplus\tau_i)$, when the two bundles are
identified along $M_j$ using $\tau_i$. So the spin structures fit together to give a
spin structure on $TY\oplus\beta_Y$, and $w_2(Y)+w_2(\beta_Y)=0$.
\end{proof}

\begin{remark}\label{rem:rokhlin}
The manifolds $C_j$ are a device, and they enter the result only through their
signatures. No connections are considered over them, and they are not to be confused
with the discs $D_j$ of Section~\ref{sec:spin}\ref{ss:discs}. The signature of a spin
four-manifold whose spin boundary is
$(M_j,\fs(\phi_i))$ is, modulo $16$, the Rokhlin invariant of that spin structure. So
\eqref{eq:signature} can be read as a formula for the Rokhlin invariant of $\partial
W$, modulo $8$, in terms of $W$ and $\beta$: the spin structure on $\partial W$ is the
one which is determined by $\fs_W$ and the trivialization $\tau_i$, and its Rokhlin
invariant is $\sigma(W)-p_1(\beta;\tau_i)$.
\end{remark}

\subsec{Proof of Theorem~\ref{thm:existence}}\label{ss:proof}
We assume Proposition~\ref{prop:spin}, so that Proposition~\ref{prop:signature} is
available. Suppose that the theorem is false, and let $W$ be as in
Proposition~\ref{prop:W}. Subtracting the two cases of \eqref{eq:signature}, we obtain
\begin{equation}\label{eq:difference}
     \bigl( p_1(\beta;\tau_1)-p_1(\beta;\tau_2) \bigr) + \sum_{j=1}^n \bigl(
     h(M_j,\phi_1) - h(M_j,\phi_2)\bigr) \equiv 0 \pmod 8 .
\end{equation}
By \eqref{eq:changeframing}, the first term is $c(\partial W, u)$, where
$u=\tau_1^{-1}\circ\tau_2$. By the definition \eqref{eq:phi}, the framings
$\nu\oplus\phi_1$ and $\nu\oplus\phi_2$ of $TW$ along the boundary are related by
$1\oplus u$, for the same map $u$. So we can evaluate $c(\partial W,u)$ by applying
\eqref{eq:changeframing} to the bundle $TW$, and \eqref{eq:defectsum} then gives
\[
     c(\partial W,u) = p_1(TW;\nu\oplus\phi_1) - p_1(TW;\nu\oplus\phi_2)
       = \sum_{j=1}^n \bigl( h(M_j,\phi_1) - h(M_j,\phi_2)\bigr) .
\]
Thus the two terms in \eqref{eq:difference} are equal. With
Lemma~\ref{lem:lie}\ref{it:lie-a}, the left-hand side of \eqref{eq:difference}, which is the
difference between the two formulae for the signature of $W$, becomes
\[
     2\sum_{j=1}^n \bigl( h(M_j,\phi_1) - h(M_j,\phi_2)\bigr)
      = 4\sum_{j=1}^n h(M_j,\phi_1) ,
\]
in which each term $h(M_j,\phi_1)$ is $\pm1$. So \eqref{eq:difference} says that
$4n\equiv 0 \pmod 8$, and $n$ is even. This contradicts \eqref{eq:nodd}, and the
theorem is proved. \qed

\begin{remark}\label{rem:orientation}
The orientations of the boundary components play no role in this argument: each
component contributes $\pm4$ to the difference between the two formulae for
$\sigma(W)$, whichever way it is oriented. What does matter is the pairing of $\tau_i$
with $\phi_i$ in Proposition~\ref{prop:spin}, together with the fact that for a Lie
framing of $\SO(3)$ the Hirzebruch defect is equal to the signature of the spin
manifold $C_\phi$, and not to its negative. If the restriction of $\fs_W$ to the
boundary were the other spin structure, as discussed after
Proposition~\ref{prop:spin}, then $\tau_1$ would be paired with $\phi_2$ and $\tau_2$
with $\phi_1$. The formula \eqref{eq:signature} would have $h(M_j,\phi_2)$ on the right
for $i=1$ and $h(M_j,\phi_1)$ for $i=2$, and the two terms in \eqref{eq:difference}
would cancel.
\end{remark}
\section{A disc of connections}\label{sec:disc}

In this section and the next we prove Proposition~\ref{prop:spin}, by verifying the
hypotheses of Lemma~\ref{lem:extension}. Here we choose the loops $\gamma_j$, we
construct the disc of connections which was described at the end of
Section~\ref{sec:spin}\ref{ss:discs}, and we compute the index of the corresponding
family of operators on the second summand. The passage to the manifold $X$ with a
long neck is made in Section~\ref{sec:analysis}. The analysis in both sections is the
linear theory of the operators $\cD_A$ on manifolds with cylindrical ends and on
manifolds with long necks, for which we refer to \cite{LockhartMcOwen},
\cite[Chapters~3 and~4]{DonFloer} and \cite[Section~7.2]{DK}. We keep the integer
$k\ge3$ of Section~\ref{sec:spin}\ref{ss:canonical}, and we fix a weight $\delta$ with
$0<\delta<1$.

\subsec{A loop in the gluing parameter, and a disc}\label{ss:loop}
Fix a component $M_j$ of $\partial W$, corresponding to a pair of instantons
$(A_1,A_2)$. We use the splitting $\g_{E_2}=\underline{\R}\oplus\cL_2$ of
\eqref{eq:gsplit}. Let $\eta$ be the unit section of the summand $\underline{\R}$, and
for $\theta\in\R/2\pi\Z$ let $u_\theta$ be the automorphism of $\g_{E_2}$ which is the
identity on $\underline{\R}$ and is multiplication by $e^{i\theta}$ on $\cL_2$: the
rotation through the angle $\theta$ about the axis $\eta$. After changing the
splitting by an isotopy, we may suppose that the section $\eta$ is constant on the end
of $K_2^+$ in the radial trivialization \eqref{eq:radial} defined by $A_2$. Then on the
end $u_\theta$ is a constant rotation $u_\theta^0\in\SO(\g_2)$.

Choose a base point $\rho_0\in\Gl$, and consider the loop
\begin{equation}\label{eq:loop}
      \rho_\theta = (u^0_\theta)^{-1}\circ \rho_0, \qquad 0\le\theta\le2\pi.
\end{equation}
It is a generator of $\pi_1(\Gl)$, and we take $\gamma_j$ to be its image under
$\Psi_T$. For each $\theta$ there is an isomorphism of bundles over $X_T$,
\begin{equation}\label{eq:Utheta}
      U_\theta : \g(\rho_\theta) \longrightarrow \g(\rho_0),
\end{equation}
which is the identity on the part of $X_T$ where $t\le 0$, in terms of $\g_{E_1}$, and
is $u_\theta$ on the part where $t\ge0$, in terms of $\g_{E_2}$. The definition
\eqref{eq:loop} is what makes these consistent on the neck. Because $u_\theta$ is
constant on the end of $K_2^+$, the isomorphism $U_\theta$ carries the connection
$A'(\rho_\theta)$ to the connection in $\g(\rho_0)$ which is obtained, by the
construction of Section~\ref{sec:moduli}\ref{ss:gluing}, from the pair $A_1$ and
$u_\theta(A_2)$.

So we are led to look for a disc of connections on $K_2$ whose boundary is the loop
$u_\theta(A_2)$. Let $A_2^\flat$ be the connection in $\g_{E_2}$ obtained by projecting
$A_2$ to the two summands in \eqref{eq:gsplit}. It preserves the splitting, and
\[
      \psi = A_2 - A_2^\flat
\]
is a one-form with values in the summand $\cL_2$ of $\g_{E_2}$. The automorphisms
$u_\theta$ preserve $A_2^\flat$, and they act on forms with values in $\cL_2$ as
multiplication by $e^{i\theta}$. So $u_\theta(A_2)=A_2^\flat+e^{i\theta}\psi$, and we
define
\begin{equation}\label{eq:disc}
      A_2(z) = A_2^\flat + z\,\psi , \qquad z\in D=\{\,z\in\C : |z|\le 1\,\}.
\end{equation}
Then $A_2(1)=A_2$, and
\begin{equation}\label{eq:equivariant}
      u_\theta\bigl(A_2(z)\bigr) = A_2(e^{i\theta}z) .
\end{equation}
The connection $A_2(0)=A_2^\flat$ is reducible. This does no harm, because the families
of connections of Section~\ref{sec:spin}\ref{ss:canonical} are not required to consist
of irreducible connections. In the radial trivialization, in which $\eta$ is constant,
the connection matrix of $A_2^\flat$ and the form $\psi$ are the components of $a_2$
along $\eta$ and perpendicular to it. So the connections $A_2(z)$ all satisfy the decay
estimate \eqref{eq:decay}, with constants independent of $z$.

For $z\in D$, let $A'(z)$ denote the connection in the bundle $\g(\rho_0)\to X_T$
obtained by the construction of Section~\ref{sec:moduli}\ref{ss:gluing} from the pair
$A_1$ and $A_2(z)$, where for every $z$ we use the trivialization \eqref{eq:radial}
defined by $A_2=A_2(1)$. By the remarks above,
\begin{equation}\label{eq:boundarydisc}
      A'(e^{i\theta}) = U_\theta\bigl(A'(\rho_\theta)\bigr) .
\end{equation}
Thus the family $A'(z)$ extends, over a disc, the loop of connections
$A'(\rho_\theta)$, which in turn is joined to the loop $A(\rho_\theta)$ of instantons by
the path $A'(\rho_\theta)+r\,a(\rho_\theta)$, $0\le r\le1$. This gives the extension of
the family of connections required in Lemma~\ref{lem:extension}\ref{it:ext-a}, with the
disc $D_j$ realized as the union of $D$ and an annulus. In the remainder of this
section and in the next we study the operators $\cD_A$ for this family, and we
construct the stabilization and the framings which the lemma requires.

\subsec{Cylindrical ends}\label{ss:cyl}
Let $Z^+$ denote either $K_1^+$ or $K_2^+$, and let $s$ be a smooth function on $Z^+$
which agrees with the cylinder coordinate on the part of the end where $s\ge1$ and
vanishes away from the end. For sections of a bundle with connection over $Z^+$, the
weighted Sobolev space $L^2_{k,\delta}$ is the completion of the compactly supported
sections in the norm
\[
     \| f\|_{k,\delta} = \| e^{\delta s} f\|_{L^2_k} .
\]
We consider connections $A$ in $\g_{E_i}$ over $Z^+$ which, in the trivialization
\eqref{eq:radial}, have the form $\dd+a$ with $a$ satisfying the estimates
\eqref{eq:decay}. The instantons $A_i$ are of this sort, and so are the connections
$A_2(z)$ of \eqref{eq:disc}. For such a connection we have the operator
\begin{equation}\label{eq:weighted}
     \cD_A : L^2_{k,\delta}\bigl(Z^+;\Lambda^1\otimes\g_{E_i}\bigr) \longrightarrow
     L^2_{k-1,\delta}\bigl(Z^+;(\Lambda^0\oplus\Lambda^+)\otimes\g_{E_i}\bigr),
\end{equation}
formed with the cylindrical metric. On the end it has the form $\partial/\partial
s+L$, up to terms which decay as $e^{-2s}$, where $L$ is a self-adjoint elliptic
operator on $S^3$. The kernel of $L$ is a copy of $\g_i$, corresponding to the
translation-invariant one-forms $v\,\dd s$ on the cylinder, and the non-zero eigenvalues
of $L$ have absolute value at least $\sqrt3$. It follows that \eqref{eq:weighted} is a
Fredholm operator, whose index is unchanged by perturbations of $a$ within the class
\eqref{eq:decay}. Elements of the cokernel are represented by solutions $(f,\omega)$
of the adjoint equation $d_Af+d_A^*\omega=0$ for which $e^{-\delta s}(f,\omega)$ is
square-integrable, and every such solution approaches a constant $(c,0)$ on the
end, with $c\in\g_i$, with exponentially decaying error.

\begin{lemma}\label{lem:invertible}
Let $i$ be $1$ or $2$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item\label{it:inv-a} If $A$ is an anti-self-dual connection on $K_i$ for which the
operator $\cD_A$ on $K_i$ is invertible, then the operator \eqref{eq:weighted} on
$K_i^+$ is invertible.
\item\label{it:inv-b} For the trivial real line bundle on $K_i^+$ with the product
connection, the operator \eqref{eq:weighted} has kernel zero and a cokernel of
dimension $1+b^+(K_i)=4$.
\end{enumerate}
\end{lemma}

\begin{proof}
These are standard; we indicate the argument. Let $a$ belong to the kernel in
\ref{it:inv-a}. In terms of the metric $g_i$ on $K_i$ and a Euclidean coordinate $x$
centred at $p_i$, we have $|a|=O(|x|^{\delta-1})$ and $|\nabla a|=O(|x|^{\delta-2})$.
So $a$ is of class $L^2_1$ on $K_i$, and it satisfies there the conformally invariant
equation $d_A^+a=0$. Since $\cD_A$ is invertible on $K_i$, it follows that
$a=d_A\xi$ for a section $\xi$, and $\xi$ is bounded. Integrating by parts on the part
of $K_i^+$ where $s\le s_0$, and using the equation $d_A^*a=0$ for the cylindrical
metric, we find that the $L^2$ norm of $a$ on this set is bounded by the integral of
$|\xi|\,|a|$ over the cross-section $s=s_0$, which tends to zero as
$s_0\to\infty$. So $a=0$.

Now let $(f,\omega)$ represent an element of the cokernel. Applying $d_A^*$ to the
adjoint equation and using $F_A^+=0$, we obtain $d_A^*d_Af=0$, and an integration by
parts, justified by the asymptotic behaviour, gives $d_Af=0$. So $f=0$, because $A$ is
irreducible. Then $\omega$ is a self-dual form with $d_A\omega=0$ which decays
exponentially on the end. As a form on $K_i$, it is square-integrable and closed
away from $p_i$, so it defines an element of the cokernel of $d_A^+$ on $K_i$, and is
therefore zero. In case \ref{it:inv-b} the argument is the same, except that $f$ may be
a non-zero constant and $\omega$ a non-zero self-dual harmonic form on $K_i$; and these
do represent elements of the cokernel.
\end{proof}

\subsec{The index of the family over the disc}\label{ss:discindex}
For $z\in D$, let $\cD_z$ be the operator \eqref{eq:weighted} on $K_2^+$ for the
connection $A_2(z)$ of \eqref{eq:disc}. These operators are a continuous family of
Fredholm operators of index zero, and by \eqref{eq:equivariant} and
Lemma~\ref{lem:invertible}\ref{it:inv-a} they are invertible when $|z|=1$. Such a family
has an index in the relative group $\KO(D,\partial D)\cong\Z/2$, which we recall. Choose
a finite-dimensional space $J_0$ of smooth, compactly supported sections of
$(\Lambda^0\oplus\Lambda^+)\otimes\g_{E_2}$ over $K_2^+$ such that the operators
\[
      \cD_z\oplus\iota : L^2_{k,\delta}\oplus J_0\longrightarrow L^2_{k-1,\delta}
\]
are surjective for all $z\in D$, where $\iota$ is the inclusion of $J_0$. The kernels
form a vector bundle $N\to D$ whose rank is the dimension of $J_0$, and over $\partial
D$ the projection to $J_0$ is an isomorphism $c:N|_{\partial D}\to\underline{J_0}$. The
index of the family is the class of the triple $(N,\underline{J_0},c)$. It is zero if and
only if, after a trivial bundle has been added to both $N$ and $\underline{J_0}$ and
$c$ has been extended by the identity, the isomorphism $c$ extends over $D$.

\begin{proposition}\label{prop:discindex}
The index of the family $\{\cD_z\}_{z\in D}$ in $\KO(D,\partial D)$ is zero.
\end{proposition}

\begin{proof}
The circle acts on forms with values in $\g_{E_2}=\underline{\R}\oplus\cL_2$ through the
automorphisms $u_\theta$: trivially on the first summand, and as multiplication by
$e^{i\theta}$ on the second. By \eqref{eq:equivariant},
\[
     u_\theta\circ \cD_z = \cD_{e^{i\theta}z}\circ u_\theta .
\]
We may choose $J_0$ to be invariant under the circle. Indeed, the translates of
any one section span a space of dimension at most three, so the span of the translates
of a finite-dimensional space is still finite-dimensional. Then $J_0=J^0\oplus J^1$,
where the circle acts trivially on $J^0$ and $J^1$ is a complex vector space on which
it acts with weight one. The circle acts on the bundle $N$, covering the rotations of
$D$, and $c$ is equivariant. Because the disc is equivariantly contractible, there is
an equivariant trivialization $N\cong D\times N_0$, where $N_0$ is the fibre over
$z=0$, and we have $N_0=N^0\oplus N^1$ as for $J_0$. In terms of this trivialization,
the isomorphism $c$ at the point $e^{i\theta}$ is
\begin{equation}\label{eq:clutch}
      R_J(\theta)\circ c_1\circ R_N(\theta)^{-1} : N_0\longrightarrow J_0 ,
\end{equation}
where $R_J(\theta)$ and $R_N(\theta)$ denote the two actions of the circle and $c_1$ is
the value of $c$ at $z=1$. The class of the triple $(N,\underline{J_0},c)$ in
$\KO(D,\partial D)\cong\pi_1(\Orth)$ is the class of the loop obtained by composing
\eqref{eq:clutch} with $c_1^{-1}$. This loop is the product of two loops, each given
by a representation of the circle, and a loop of rotations through the angle
$\theta$ in $m$ mutually orthogonal planes represents $m$ mod $2$ in the stable
fundamental group. So the class of the triple is $\dim_\C J^1+\dim_\C N^1$ mod $2$,
which is the same as
\[
      \dim_\C N^1 - \dim_\C J^1 \bmod 2 .
\]

To compute this, consider the operator $\cD_0$, for the connection $A_2^\flat$. It
preserves the decomposition of the forms according to \eqref{eq:gsplit}, and is the
direct sum of the operator $d^*\oplus d^+$ with real coefficients and a complex-linear
operator $\cD^{\cL}$ on the forms with values in $\cL_2$. Taking the invariant part and
the part of weight one in the exact sequence
\[
     0\to N_0\to L^2_{k,\delta}\oplus J_0 \to L^2_{k-1,\delta}\to 0,
\]
we see that $\dim_\R N^0-\dim_\R J^0$ is the index of $d^*\oplus d^+$, which is $-4$
by Lemma~\ref{lem:invertible}\ref{it:inv-b}, and that $\dim_\C N^1-\dim_\C J^1$ is the
complex index of $\cD^{\cL}$. Since the index of $\cD_0$ is zero, the complex index
of $\cD^{\cL}$ is $2$, which is even.
\end{proof}

\begin{corollary}\label{cor:stabilize}
There are a finite-dimensional real vector space $J$ and continuous families of
linear maps
\[
      \iota_z: J\to L^2_{k-1,\delta}, \qquad \pi_z : L^2_{k,\delta}\to J,
      \qquad r_z:J\to J, \qquad z\in D,
\]
with the following properties.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item\label{it:stab-a} The operator
\[
      \hat\cD_z = \begin{pmatrix} \cD_z & \iota_z \\ \pi_z & r_z \end{pmatrix} :
      L^2_{k,\delta}\oplus J \longrightarrow L^2_{k-1,\delta}\oplus J
\]
is invertible for every $z\in D$.
\item\label{it:stab-b} For $z$ in a neighbourhood of $\partial D$, we have $\iota_z=0$,
$\pi_z=0$ and $r_z=1$, so that $\hat\cD_z=\cD_z\oplus 1_J$.
\item\label{it:stab-c} There is a compact set $K\subset K_2^+$ such that the sections
$\iota_z(j)$ are smooth and supported in $K$, and $\pi_z$ is given by the $L^2$ inner
products with finitely many smooth sections supported in $K$.
\end{enumerate}
\end{corollary}

\begin{proof}
By Proposition~\ref{prop:discindex}, after replacing $J_0$ by $J=J_0\oplus\R^m$ for
some $m$, and extending $\iota$ by zero, we can find an isomorphism of vector bundles
$\tilde c:N\to\underline{J}$ over $D$ which agrees with the projection $c$ over
$\partial D$. The operators $\cD_z$ are invertible for $z$ in a neighbourhood of
$\partial D$, and we may suppose that $\tilde c$ agrees with the projection to $J$
throughout such a neighbourhood. Let $\Pi_z$ be a continuous family of bounded
projections of $L^2_{k,\delta}\oplus J$ onto the kernels $N_z$ of $\cD_z\oplus\iota$,
and put
\[
      \ell_z = \tilde c_z\circ\Pi_z + \pr_J\circ(1-\Pi_z) :
      L^2_{k,\delta}\oplus J\longrightarrow J .
\]
The operator $\cD_z\oplus\iota$ is surjective with kernel $N_z$, and the restriction
of $\ell_z$ to $N_z$ is the isomorphism $\tilde c_z$. So the operator with rows
$\cD_z\oplus\iota$ and $\ell_z$ is invertible. Near $\partial D$ we have
$\ell_z=\pr_J$, and the operator is triangular; it therefore remains invertible if
$\iota$ is replaced by $\iota_z=\varepsilon(z)\,\iota$, where $\varepsilon$ is a
cut-off function which vanishes near $\partial D$ and is equal to $1$ outside the
region where $\ell_z=\pr_J$. Writing $\ell_z=(\pi_z,r_z)$, we have \ref{it:stab-a}
and \ref{it:stab-b}. The maps $\iota_z$ have the form required in
\ref{it:stab-c}. As for $\pi_z$, its components are continuous linear functionals on
$L^2_{k,\delta}$, and the functionals given by the inner product with a smooth,
compactly supported section are dense among these. Invertibility is an open
condition and $D$ is compact, so we may replace $\pi_z$ by an approximation of the
required form without changing it near $\partial D$.
\end{proof}
\section{Operators on a long neck}\label{sec:analysis}

In this section we study the operators $\cD_A$ on the manifold $X_T$ when $T$ is
large: for the connections $A'(z)$ of Section~\ref{sec:disc}\ref{ss:loop}, with the
stabilization provided by Corollary~\ref{cor:stabilize}, and for the connections
$A'(\rho)$. We describe their kernels, we calculate the derivative of the gluing map
$\Psi_T$, and we then complete the proof of Proposition~\ref{prop:spin}.

\subsec{The operators on $X_T$}\label{ss:neckops}
For $T>0$, let $\omega_T\ge1$ be a smooth function on $X_T$ which is equal to $1$ on
$K_1^\circ\cup K_2^\circ$, and is equal to $e^{\delta(T-|t|)}$ on the part of the neck
where $1\le|t|\le T-1$. We choose these functions so that $\omega_T e^{-\delta(T-|t|)}$
and the derivatives of $\log\omega_T$ are bounded on the neck independently of $T$.
On $X_T$ we use the norms
\begin{equation}\label{eq:normT}
     \|f\|_{k,T} = \|\omega_T\, f\|_{L^2_k(X_T)} .
\end{equation}
For fixed $T$ these are equivalent to the usual Sobolev norms. For $z\in D$, let
$A'(z)$ be the connection in $\g(\rho_0)\to X_T$ defined at the end of
Section~\ref{sec:disc}\ref{ss:loop}, and let
\begin{equation}\label{eq:DTz}
      \hat\cD_{T,z} = \begin{pmatrix} \cD_{A'(z)} & \iota_z \\ \pi_z & r_z
      \end{pmatrix}
\end{equation}
be the operator from $L^2_k(X_T;\Lambda^1\otimes\g(\rho_0))\oplus J$ to
$L^2_{k-1}(X_T;(\Lambda^0\oplus\Lambda^+)\otimes\g(\rho_0))\oplus J$ in which $\iota_z$,
$\pi_z$ and $r_z$ are as in Corollary~\ref{cor:stabilize}. This makes sense when $T$ is
large, because the compact set $K$ is then contained in the part of $X_T$ on which
$\g(\rho_0)$ is $\g_{E_2}$ and $A'(z)$ is $A_2(z)$. We fix a constant $s_*\ge 1$ such
that $K$ does not meet the part of the end of $K_2^+$ where $s\ge s_*$. The operator
$\hat\cD_{T,z}$ differs from $\cD_{A'(z)}\oplus 1_J$ by an operator of finite rank, so
by \eqref{eq:dim} its index is $3$.

\begin{proposition}\label{prop:rightinverse}
There are constants $T_0$, $C$ and $\epsilon>0$ such that the following hold for all
$T\ge T_0$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item\label{it:ri-a} For every $z\in D$, the operator $\hat\cD_{T,z}$ is surjective, and
it has a right inverse $Q_{T,z}$, depending continuously on $z$, whose operator norm
with respect to the norms \eqref{eq:normT} is at most $C$.
\item\label{it:ri-b} For every $\rho\in\Gl$, the operator $\cD_{A'(\rho)}$ is
surjective, and it has a right inverse with the same bound.
\item\label{it:ri-c} The same is true, with $2C$ in place of $C$, if $A'(z)$ or
$A'(\rho)$ is replaced by $A'(z)+\alpha$ or $A'(\rho)+\alpha$, where $\alpha$ is a
one-form with $\|\alpha\|_{k,T}\le\epsilon$.
\end{enumerate}
\end{proposition}

\begin{proof}
This is the standard construction of a right inverse on a manifold with a long neck
from inverses on the two halves; see \cite[Sections~3.3 and~4.4]{DonFloer} and
\cite[Section~7.2.2]{DK}. The exponential weights are needed because the
translation-invariant operator on the cylinder has a kernel. With the weights, the
operators on $K_1^+$ and $K_2^+$ are invertible, by
Lemma~\ref{lem:invertible}\ref{it:inv-a} and
Corollary~\ref{cor:stabilize}\ref{it:stab-a}, with inverses which are bounded uniformly
in $z$. In brief, a section $f$ on $X_T$ is written as $f_1+f_2$, where $f_1$ is
supported where $t\le1$ and $f_2$ where $t\ge-1$; the inverses on $K_1^+$ and $K_2^+$
are applied to $f_1$ and to $f_2$, the latter together with the component in $J$; and
the results are cut off by functions which are supported where $t\le T/2$ and where
$t\ge -T/2$ respectively, and whose derivatives are $O(T^{-1})$. On the supports of
these functions, $\omega_T$ is bounded by a constant multiple of the weight
$e^{\delta s_i}$, and the connections concerned differ by $O(e^{-T})$, by
\eqref{eq:decay}. The result is an operator $Q^0$ of norm at most $C$ for which the
norm of $\hat\cD_{T,z}Q^0-1$ is at most $C(T^{-1}+e^{-T})$, and the right inverse
is $Q^0(\hat\cD_{T,z}Q^0)^{-1}$. Part \ref{it:ri-c} follows, because multiplication by
$\alpha$ is an operator from $L^2_k$ to $L^2_{k-1}$ whose norm with respect to
\eqref{eq:normT} is at most a constant multiple of $\|\alpha\|_{k,T}$.
\end{proof}

We now describe the kernels. Let $\lambda_T:\R\to[0,1]$ be a smooth function with
$\lambda_T(t)=1$ for $|t|\le T-s_*-1$ and $\lambda_T(t)=0$ for $|t|\ge T-s_*$, with
derivatives bounded independently of $T$. For $v\in\g_1$, let
\begin{equation}\label{eq:bv}
       b_v = \lambda_T(t)\, v\,\dd t .
\end{equation}
This is a one-form on $X_T$, supported in the neck, with values in the bundle
$\g(\rho)$ for any $\rho$; we use the first trivialization to define it.

\begin{lemma}\label{lem:kernel}
Let $P$ be any one of the operators in Proposition~\ref{prop:rightinverse}, let $Q$ be
its right inverse, and let $\cK_P$ be its kernel, a space of dimension three. For
$v\in\g_1$, let $a_v$ be the one-form component of the element
$(b_v,0)-QP(b_v,0)$ of $\cK_P$; for the operators which do not involve $J$, the second
entry is to be omitted. Then, for $T\ge T_0$:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item\label{it:ker-a} on the collar where $|t|\le1$ we have $|a_v - v\,\dd t|\le C
e^{-\delta T}|v|$, and on $X_T$ we have $\|a_v\|_{L^2}\le C\sqrt{T}\,|v|$;
\item\label{it:ker-b} the map
\begin{equation}\label{eq:ev}
      \ev : \cK_P\longrightarrow \g_1, \qquad
      \ev(a) = \frac{1}{2\pi^2}\int_{\{0\}\times S^3} a\bigl(\partial/\partial
      t\bigr),
\end{equation}
is an isomorphism when $T$ is sufficiently large, and $|\ev(a_v)-v|\le
Ce^{-\delta T}|v|$.
\end{enumerate}
\end{lemma}

\begin{proof}
The form $b_v$ is supported away from the set $K$, so $P(b_v,0)=(\cD_{A}b_v,0)$,
where $A$ is the connection concerned. On the neck, in the first trivialization, $A$
has the form $\dd+a'+\alpha$, where $|\nabla^ja'|\le C_je^{-2(T-|t|)}$ by
\eqref{eq:decay} and $\alpha$ is the perturbation in
Proposition~\ref{prop:rightinverse}\ref{it:ri-c}. We have $\dd^*(\lambda_T v\,\dd
t)=-\lambda_T' v$ and $\dd^+(\lambda_T v\,\dd t)=0$. So $\cD_Ab_v$ is the sum of three
terms: the term $(-\lambda_T'v,0)$, which is supported where $\omega_T$ is bounded;
a term which is bounded pointwise, with its derivatives, by $Ce^{-2(T-|t|)}|v|$, and
whose norm is therefore bounded by $C|v|$ because $\delta<2$; and a term bilinear in
$\alpha$ and $b_v$, whose norm is at most $C\|\alpha\|_{k,T}|v|$. Hence
\begin{equation}\label{eq:Pbv}
      \| P(b_v,0)\|_{k-1,T}\le C\,|v| ,
\end{equation}
and $\|QP(b_v,0)\|_{k,T}\le C|v|$. On the collar $\omega_T$ is at least
$e^{\delta(T-1)}$, so the $L^2_k$ norm on the collar of the one-form component of
$QP(b_v,0)$ is at most $Ce^{-\delta T}|v|$, and so is its supremum, by the Sobolev
embedding theorem. Since $b_v=v\,\dd t$ on the collar, this gives the first part of
\ref{it:ker-a}. The second part holds because the $L^2$ norm of $b_v$ is at most
$C\sqrt{T}|v|$, while that of the correction is at most $C|v|$. The estimate in
\ref{it:ker-b} follows from \ref{it:ker-a}. It shows that $v\mapsto a_v$ is injective
when $T$ is large, hence an isomorphism from $\g_1$ to $\cK_P$, and that $\ev$ is an
isomorphism.
\end{proof}

\subsec{The derivative of the gluing map}\label{ss:dPsi}
We now describe the family $a(\rho)$ of
Proposition~\ref{prop:gluing}\ref{it:glue-b}. Fix $T\ge T_0$. For $\rho\in\Gl$, let
$Q_\rho$ be the right inverse of $\cD_{A'(\rho)}$ whose image is the orthogonal
complement of the kernel, with respect to the inner product which defines the norm
$\|\cdot\|_{k,T}$. It satisfies the bound in
Proposition~\ref{prop:rightinverse}\ref{it:ri-b}, and it is natural with respect to
isomorphisms of bundles. We seek a one-form $a=Q_\rho(0,\varphi)$, where $\varphi$ is a
self-dual two-form with values in $\g(\rho)$. Then $d^*_{A'(\rho)}a=0$ and
$d^+_{A'(\rho)}a=\varphi$, and the equation $F^+_{A'(\rho)+a}=0$ becomes
\begin{equation}\label{eq:fixedpoint}
      \varphi + (a\wedge a)^+ = -F^+_{A'(\rho)}, \qquad a = Q_\rho(0,\varphi).
\end{equation}
By \eqref{eq:Fplus}, the right-hand side is supported where $1\le|t|\le2$ and its
norm $\|\cdot\|_{k-1,T}$ is at most $Ce^{-(2-\delta)T}$. The quadratic term satisfies
$\|(a\wedge a)^+\|_{k-1,T}\le C\|a\|_{k,T}^2$. So by the contraction mapping theorem,
when $T$ is large the equation \eqref{eq:fixedpoint} has a unique small solution,
which we call $a(\rho)$, and
\begin{equation}\label{eq:asmall}
      \|a(\rho)\|_{k,T}\le C e^{-(2-\delta)T} .
\end{equation}
The connection $A(\rho)=A'(\rho)+a(\rho)$ is anti-self-dual, and it is regular by
Proposition~\ref{prop:rightinverse}\ref{it:ri-c}.

To differentiate with respect to $\rho$ we need local trivializations of the family of
bundles $\g(\rho)$. Fix $\rho_*\in\Gl$, and let $\chi:\R\to[0,1]$ be a smooth function
with $\chi(t)=0$ for $t\le-1$ and $\chi(t)=1$ for $t\ge 1$. For $\zeta\in\g_1$, put
$\rho=\rho_*\exp(\ad_\zeta)$, and let
\begin{equation}\label{eq:chart}
      f_\zeta : \g(\rho_*)\longrightarrow\g(\rho)
\end{equation}
be the isomorphism which is the identity on the part of $X_T$ where $t\le-1$, in terms
of $\g_{E_1}$, is the identity on the part where $t\ge1$, in terms of $\g_{E_2}$, and
on the collar is given in the first trivialization by
$\exp(-\chi(t)\ad_\zeta)$. Because $\rho^{-1}\rho_*=\exp(-\ad_\zeta)$, these fit
together. On the collar $A'(\rho)$ is the product connection, so
\begin{equation}\label{eq:varpi}
      f_\zeta^*A'(\rho) = A'(\rho_*) + \varpi(\zeta), \qquad
      \varpi(\zeta) = -\chi'(t)\,\zeta\,\dd t .
\end{equation}
The one-form $\varpi(\zeta)$ has values in $\g_1$ and is supported in the collar. It is
closed, and the connections \eqref{eq:varpi} are flat on the collar, so that
\begin{equation}\label{eq:Fconstant}
      F_{f_\zeta^*A'(\rho)} = F_{A'(\rho_*)} \qquad\text{for all $\zeta$.}
\end{equation}
In this chart, the derivative at $\zeta=0$ in the direction of $\xi\in\g_1$ is the
derivative along the tangent vector $\dot\rho=\rho_*\ad_\xi$ to $\Gl$, for which
$\xi_1(\dot\rho)=\xi$ in the notation of
Section~\ref{sec:moduli}\ref{ss:basepoint}.

By naturality, $f_\zeta^*a(\rho)$ is the solution of the equations
\eqref{eq:fixedpoint} for the connection $A'(\rho_*)+\varpi(\zeta)$. The operators
$\cD_{A'(\rho_*)+\varpi(\zeta)}$ depend on $\zeta$ through multiplication by
$\varpi(\zeta)$, which is bounded with respect to the norms \eqref{eq:normT}
independently of $T$. So the corresponding right inverses are differentiable in
$\zeta$, with derivatives bounded independently of $T$. The right-hand side of
\eqref{eq:fixedpoint} does not depend on $\zeta$, by \eqref{eq:Fconstant}. So when we
differentiate \eqref{eq:fixedpoint} and use \eqref{eq:asmall}, we obtain
\begin{equation}\label{eq:dasmall}
      \bigl\|\partial_\xi \bigl(f_\zeta^*a(\rho)\bigr)\bigr\|_{k,T} \le
      Ce^{-(2-\delta)T}\,|\xi|
\end{equation}
for the derivative at $\zeta=0$ in the direction $\xi$. Since $\delta<1$ and
$\omega_T\ge1$, the estimates \eqref{eq:asmall} and \eqref{eq:dasmall} give the bounds
stated in Proposition~\ref{prop:gluing}\ref{it:glue-b}.

\begin{lemma}\label{lem:pairing}
Let $\rho_*\in\Gl$, let $\xi,v\in\g_1$, and let $A=A(\rho_*)$. Let $\dot A$ be the
derivative at $\zeta=0$, in the direction $\xi$, of the family of connections
$f_\zeta^*A(\rho)$ in $\g(\rho_*)$, and let $a_v\in\ker\cD_A$ be the element defined in
Lemma~\ref{lem:kernel}. Then
\[
      \langle \dot A, a_v\rangle_{L^2(X_T)} = -2\pi^2\,\langle\xi,v\rangle +
      \epsilon_T\,|\xi|\,|v| ,
\]
where $\epsilon_T$ is bounded by a quantity which is independent of $\rho_*$ and tends
to zero as $T\to\infty$.
\end{lemma}

\begin{proof}
We have $\dot A=\varpi(\xi)+\dot a$, where $\dot a$ is estimated by
\eqref{eq:dasmall}. By Lemma~\ref{lem:kernel}\ref{it:ker-a},
\[
     \langle\varpi(\xi),a_v\rangle_{L^2}
       = -\int_{-1}^{1}\chi'(t)\,\dd t \int_{S^3}\langle \xi,v\rangle
         + O\bigl(e^{-\delta T}|\xi|\,|v|\bigr)
       = -2\pi^2\langle\xi,v\rangle + O\bigl(e^{-\delta T}|\xi|\,|v|\bigr),
\]
and $|\langle\dot a,a_v\rangle_{L^2}|\le Ce^{-(2-\delta)T}\sqrt{T}\,|\xi|\,|v|$.
\end{proof}

\begin{corollary}\label{cor:framing}
For all sufficiently large $T$, the map $\Psi_T$ is an immersion, and the isomorphism
\[
     \ev\circ\, d\Psi_T : T_\rho\Gl\longrightarrow\g_1
\]
is homotopic, through isomorphisms and continuously in $\rho\in\Gl$, to the map
$\dot\rho\mapsto -\xi_1(\dot\rho)$. In other words, the framing of $TM_j$ defined by
$\ev$ is homotopic to the framing $\phi_1$ of \eqref{eq:phi} composed with $-1$.
\end{corollary}

\begin{proof}
The tangent vector $d\Psi_T(\dot\rho)$, for $\dot\rho=\rho_*\ad_\xi$, is represented by
the form $\dot A$ of Lemma~\ref{lem:pairing}. Under the identification of the tangent
space of the moduli space with $\ker\cD_A$, it corresponds to the $L^2$-orthogonal
projection $\Pi\dot A$ of $\dot A$ to $\ker\cD_A$, because $\dot A-\Pi\dot A$ lies in
the image of $d_A$. Since $a_v$ is in $\ker\cD_A$, we have $\langle\Pi\dot
A,a_v\rangle=\langle\dot A,a_v\rangle$. Let $e_1,e_2,e_3$ be an orthonormal basis of
$\g_1$, and write $\Pi\dot A=\sum_b m_b(\xi)\,a_{e_b}$. Lemma~\ref{lem:pairing} says
that the matrix of the linear map $m$ is
\[
       \bigl(-2\pi^2 + O(\epsilon_T)\bigr)\,G^{-1},
\]
where $G$ is the matrix of inner products of the forms $a_{e_b}$, which is positive
definite. So $m$ is invertible when $T$ is large, which shows that $\Psi_T$ is an
immersion, and $m$ can be deformed to $-1$ through invertible matrices, by deforming
$G$ to the identity through positive-definite matrices and the error term to zero.
Finally, $\ev(\Pi\dot A)=\sum_b m_b(\xi)\ev(a_{e_b})$, and $\ev(a_{e_b})$ differs from
$e_b$ by at most $Ce^{-\delta T}$, by Lemma~\ref{lem:kernel}\ref{it:ker-b}. All the
estimates are uniform in $\rho_*$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:gluing}\ref{it:glue-b}]
The family $a(\rho)$ has been constructed, and the estimates have been proved. By
\eqref{eq:asmall}, the connections $A(\rho)$ converge to $A_1$ and $A_2$ on compact
subsets of $K_1^+$ and $K_2^+$ as $T\to\infty$, so $\Psi_T$ maps $\Gl$ to the component
of $M^w_3(X,g_T)$ which corresponds to the pair $(A_1,A_2)$. By
Corollary~\ref{cor:framing} it is an immersion of one closed three-manifold in
another, hence a covering map. Both $\Gl$ and the component are copies of $\SO(3)$,
by Proposition~\ref{prop:gluing}\ref{it:glue-a}, so the covering has one sheet.
\end{proof}

\subsec{Proof of Proposition~\ref{prop:spin}}\label{ss:proofspin}
We verify the hypotheses of Lemma~\ref{lem:extension}. Fix $T\ge T_0$, large enough
for the results of this section to apply to each of the $n$ pairs of instantons. For
each $j$ we realize the disc $D_j$ as the union of an annulus $[0,1]\times\gamma_j$,
with coordinates $(r,\theta)$, whose boundary component $\{1\}\times\gamma_j$ is the
loop $\gamma_j\subset M_j$, and the disc $D$, attached to the annulus by
$e^{i\theta}\mapsto(0,\theta)$. Over the two parts of $D_j$ we have the following
bundles, connections and operators, all with the metric $g_T$.
\begin{enumerate}[label=(\arabic*),leftmargin=2.2em]
\item Over the annulus: at the point $(r,\theta)$, the bundle $\g(\rho_\theta)$ with
the connection $A'(\rho_\theta)+r\,a(\rho_\theta)$, and the operator
$\cD_{A'(\rho_\theta)+ra(\rho_\theta)}\oplus 1_J\oplus 0$ on
$\Omega^1\oplus J\oplus\R$. These operators are surjective, by
Proposition~\ref{prop:rightinverse}\ref{it:ri-c} and \eqref{eq:asmall}. At $r=1$ the
connections are those of the family over $W$ at the points of $\gamma_j$, and the
operators are the direct sum of the identity on $J$ and the operators
\eqref{eq:param-op}, because the path of metrics $g_r$ is constant near the boundary
of $W$.
\item Over $D$: at the point $z$, the bundle $\g(\rho_0)$ with the connection $A'(z)$,
and the operator $\hat\cD_{T,z}\oplus 0$ on
$\Omega^1\oplus J\oplus\R$, which is surjective by
Proposition~\ref{prop:rightinverse}\ref{it:ri-a}. At $z=e^{i\theta}$, by
Corollary~\ref{cor:stabilize}\ref{it:stab-b} and \eqref{eq:boundarydisc}, this is the
operator in (1) for the point $(0,\theta)$, when the bundles $\g(\rho_0)$ and
$\g(\rho_\theta)$ are identified by $U_\theta$.
\end{enumerate}
These fit together to give a family of connections parametrized by $D_j$ which
extends the family over $\gamma_j$, as required in
Lemma~\ref{lem:extension}\ref{it:ext-a}, and a family of surjective operators which
differ from the operators $\cD_A\oplus0$ by operators of finite rank. This is a
stabilization of the kind required in \ref{it:ext-b}, with $J_1=J\oplus\R$ and
$J_2=J$. Let $\cK\to D_j$ be its kernel bundle. It has rank four, and its restriction
to $\gamma_j$ is $TW|_{\gamma_j}$.

It remains to produce the framings in \ref{it:ext-c}. The isomorphisms $U_\theta$ are
the identity where $t\le0$, in terms of $\g_{E_1}$. So over the whole of $D_j$ the
fibre at the base point $p$ of the bundle of the family is identified with $\g_1$ by
the first trivialization, and this is a framing of the base-point bundle over $D_j$
which coincides with $\tau_1$ on $\gamma_j$, by the definition \eqref{eq:tau} of
$\tau_1$. For the same reason, the map $\ev$ of \eqref{eq:ev} is defined on the
kernels of all the operators in (1) and (2), compatibly with $U_\theta$, and by
Lemma~\ref{lem:kernel}\ref{it:ker-b} it is an isomorphism in each case. So
\[
      \ev\oplus 1 : \cK\longrightarrow \g_1\oplus\R
\]
is a framing of $\cK$ over $D_j$. On $\gamma_j$, where $\cK$ is
$TM_j\oplus\underline{\R}$, the framing of $TM_j$ defined by $\ev$ is homotopic to
$\phi_1$ composed with $-1$, by Corollary~\ref{cor:framing}, and the summand
$\underline{\R}$ is spanned by $\partial/\partial r=-\nu$. So the framing of $\cK$ is
homotopic on $\gamma_j$ to $\nu\oplus\phi_1$, up to a constant change of basis. This
verifies \ref{it:ext-c}, and completes the proof of Proposition~\ref{prop:spin}. With
it, the proofs of Theorem~\ref{thm:existence}, of Proposition~\ref{prop:main} and of
the results stated in the introduction are complete. \qed
\section{Comparison with a construction of Donaldson}\label{sec:donaldson}

In \cite[Section~3]{DonDurham}, Donaldson describes a different way to detect the
three-dimensional gluing parameter of a connected sum, by means of a cohomology class
of degree one with coefficients $\Z/2$ on the space of connections. For the connected
sum of two K3 surfaces, one can see both that this construction is effective when the
neck is long, and why it does not distinguish between two decompositions. We explain
this here. The discussion is independent of the proofs in the rest of the paper.

\subsec{The class $u_1$}\label{ss:u1}
In this section only, we consider an $\SU(2)$ bundle $E$ over a closed, simply
connected, spin four-manifold, so that $w=0$, and we suppose that the instanton number
$\kappa=c_2(E)$ is even. The spin bundles and the bundle $E$ are quaternionic, so the
Dirac operator coupled to $E$ is the complexification of a real operator, and the index
of the real operator has the same parity as $\kappa$. The determinant line of the
family of real operators is a real line bundle over the space of connections, on which
the gauge transformation $-1$ acts as $(-1)^\kappa$. So, when $\kappa$ is even, it
descends to a real line bundle over $\cB^*$, and we write
\[
     u_1 \in H^1(\cB^*;\F)
\]
for its first Stiefel--Whitney class. This is the class introduced in \cite{Don86}. The
construction is recalled in \cite[Section~3(a)]{DonDurham}, where the class is called
$u$.

Suppose that the manifold is a connected sum, and that $\kappa=\kappa_1+\kappa_2$,
where $\kappa_1$ and $\kappa_2$ are both odd. Then the restriction of $u_1$ to a gluing
parameter space $\Gl\cong\SO(3)$ is the generator of $H^1(\SO(3);\F)$. This is
\cite[equation~(8)]{DonDurham}, where it is derived from the excision property of the
index, as in \cite{Don86}. The reason is that a generator of the fundamental
group of $\SO(3)$ lifts to a path from $1$ to $-1$ in $\SU(2)$, and $-1$ acts as $-1$
on the determinant line for one of the two summands, where the index is odd.
Consequently $u_1^3$ evaluates to $1$ on $\Gl$. When $\kappa_1$ and $\kappa_2$ are
both even, the restriction of $u_1$ to $\Gl$ is zero.

Recall that a class $\Sigma\in H_2(X;\Z)$ determines a two-dimensional cohomology class
$\mu(\Sigma)$ on $\cB^*$, which has geometric representatives of codimension two,
supported near a surface representing $\Sigma$ \cite[Sections~5.2 and~9.2]{DK}. When a
moduli space of dimension $2d+3$ is cut down by $d$ such representatives, the result is
a three-manifold. For a generic metric it is compact, provided that
$4\kappa>6+3b^+$ \cite[Section~3(c)]{DonDurham}, and one can then evaluate $u_1^3$ on
it.

Here is an example on $X=K_1\mathbin{\#}K_2$, with $\kappa_1=\kappa_2=5$. On a K3
surface, the moduli space with $\kappa=5$ has dimension $28$, and is cut down to
dimension zero by fourteen surfaces. On $X$, the moduli space with $\kappa=10$ has
dimension $59$, and is cut down to dimension three by twenty-eight surfaces. For a
symmetric bilinear form $Q$, let $Q^{[m]}$ denote the symmetric multilinear function of
$2m$ variables obtained by summing, over all ways of dividing the variables into $m$
unordered pairs, the product of the values of $Q$ on the pairs. This is the divided
power $Q^m/m!$, in the notation of \cite[Section~2(d)]{DonDurham}. By
\cite[Proposition~7.13]{KM95}, the invariant of the K3 surface defined by the moduli
space with $\kappa=5$ is $Q^{[7]}$, where $Q$ is the intersection form. Choose fourteen
classes in $H_2(K;\Z)$ forming seven mutually orthogonal pairs, with intersection
number $\pm1$ within each pair: for instance, the standard bases of the three
hyperbolic summands, and two pairs of adjacent simple roots in each $E_8$ summand,
chosen so that roots in different pairs are orthogonal. Only one term of $Q^{[7]}$ is
then non-zero, and the invariant is $\pm1$. If we take such classes on $K_1$ and on
$K_2$, and a metric on $X$ with a long neck, then the cut-down moduli space consists of
an odd number of copies of $\Gl$, and the evaluation of $u_1^3$ on it is $1$. If
instead thirteen of the classes are taken from one summand and fifteen from the other,
then the cut-down moduli space is empty when the neck is long. Both statements follow
from the analysis in \cite[Section~3(d)]{DonDurham}. That analysis applies
when the number $d_i$ of classes taken from each summand is greater than
$\frac32(1+b^+(K_i))=6$. It shows that, when the neck is long, the cut-down moduli
space is a union of copies of $\Gl$, one for each pair of points in the cut-down
moduli spaces of the two summands, where the instanton numbers $\kappa_i$ on the
summands are determined by $d_i=4\kappa_i-6$; and there are no such pairs unless
$\kappa_1$ and $\kappa_2$ are integers. The conclusion is
\cite[Theorem~13]{DonDurham}, in which the only terms left undetermined are those of
degree at most $6$ in the classes from one of the summands.

\subsec{Dependence on the metric}\label{ss:path}
The difficulty in using this to compare two decompositions of $X$ is visible from one
more dimension count. If the moduli space has dimension $2d+3$, then the moduli space
with instanton number smaller by one has dimension $2d-5$. Consider an ideal
connection which consists of a point of the latter moduli space and a single point $x$
of the manifold. The point $x$ can lie on the intersection of two of the $d$ surfaces,
and there are then $d-2$ constraints on the background connection, which therefore
belongs to a cut-down moduli space of dimension
\[
      2d-5-2(d-2) = -1 .
\]
So ideal connections of this sort occur at isolated points in a generic one-parameter
family of metrics. The link of such an ideal connection in the cut-down parametrized
moduli space is again a copy of $\SO(3)$: this time, the gluing parameter for the
instanton concentrated at $x$. The class $u_1^3$ is non-zero on this link also. Thus
the property of $u_1$ which detects the gluing parameter of the connected sum is the
same property which makes the evaluation depend on the metric.

This is made precise in \cite[equation~(9) and Theorem~10]{DonDurham}. Let
$\vartheta_g$ denote the multilinear function of $d$ classes defined by evaluating
$u_1^3$ on the cut-down moduli space for the metric $g$. Then for two metrics $g_0$
and $g_1$,
\[
      \vartheta_{g_1} - \vartheta_{g_0} = Q\cdot\alpha ,
\]
where $Q$ is the intersection form, $\alpha$ is a multilinear function of $d-2$
classes which counts the ideal connections just described along a path from $g_0$ to
$g_1$, and the product is the symmetric product, formed by summing over the ways of
distributing the arguments between the two factors. So an invariant is obtained only in
the quotient by the ideal generated by $Q$.

For $X=K_1\mathbin{\#}K_2$, this quotient loses the product of the invariants of the
two summands. Let $Q_1$ and $Q_2$ be the intersection forms of the summands, extended
by zero to $H_2(X;\Z)$, so that $Q=Q_1+Q_2$, and work mod $2$. By singling out one of
the pairs, one sees that
\[
      Q_i\cdot Q_i^{[m]} = (m+1)\,Q_i^{[m+1]} .
\]
It follows that
\[
      (Q_1+Q_2)\cdot Q_1^{[6]}\, Q_2^{[7]}
      = 7\,Q_1^{[7]}\,Q_2^{[7]} + 8\,Q_1^{[6]}\,Q_2^{[8]}
      \equiv Q_1^{[7]}\,Q_2^{[7]} \pmod 2 .
\]
So the function $Q_1^{[7]}Q_2^{[7]}$, which is what the calculation above gives for a
metric with a long neck, lies in the ideal generated by $Q$. The same is true when $7$
and $7$ are replaced by any two odd positive integers. This remark concerns only the
product terms; we have not examined the terms of low degree in
\cite[Theorem~13]{DonDurham}. At the end of \cite[Section~3(d)]{DonDurham}, Donaldson
reports that he had found no example in which these invariants could be put to use,
arithmetical factors having intervened in the simple cases he had examined. The
example here behaves in the same way.

In the argument of this paper, by contrast, no surfaces are used, and nothing can be
absorbed by a concentrated instanton: after the loss of one unit of charge the moduli
space has dimension $-5$, which is still negative in a one-parameter family, and the
non-zero $w_2$ excludes the trivial connection as a background. The price is that the
class $u_1$ is not available, because $w$ is not zero: for the bundle considered in
this paper, the space $\cB^*$ is simply connected, by
Lemma~\ref{lem:connected}. The place of $u_1$ is taken by the two trivializations of
the base-point fibration and by the canonical spin structure of
Section~\ref{sec:spin}.

\end{document}